\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[hypertexnames=false]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cOm}{\mathcal{O}^{*}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Ord}{\operatorname{Ord}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\dist}[1]{\lVert #1\rVert}

\begin{document}

\hypersetup{pdftitle={Linear independence of Lambert series over squarefree exponents at odd bases},
pdfauthor={Shawn Krisman}}

\title[Squarefree Lambert series at odd bases]{Linear independence of Lambert series over squarefree exponents at
odd bases}

\author{Shawn Krisman}


\begin{abstract}
For an integer $B$ with $|B|\ge2$ let $S(B)=\sum_{n\ge1}2^{\omega(n)}B^{-n}$, the sum of $1/(B^m-1)$ over
squarefree $m$. We prove that for every odd $b\ge3$ and every $r\ge1$ the numbers $1$, $S(b^j)$ $(1\le j\le r)$ and
$S(-b^j)$ ($j\le r$ odd) are linearly independent over $\QQ$. Irrationality of $S(b)$ itself follows from Ringer's
theorem that $S(B)$ is normal in base $B$ when $B\ge2$ is not a power of $2$. By our reading, his results also cover
$S(-b)$ and exactly the combinations whose coefficient function factors over the primes. The new cases are the
combinations whose coefficient does not factor, for example $S(b)+c_2S(b^2)+c_3S(b^3)$ with $c_2c_3\ne0$, or
$S(b)+dS(-b^3)$ with $d\ne0$. The proof is elementary
and independent of normality. It combines an exact cancellation of $K$ digits by a signed sum of $8^{K/4}$ tails,
an exact prime shift that doubles one surviving coefficient about $K\log_2b$ times, a doubling lemma modulo
$b^{K+\sigma}$, and Brun's pure sieve. The cancellation uses a new array built from signed octagons. It needs
$b>\sqrt8$, where the array of earlier work needed $b>\sqrt{12}$, and so it covers $b=3$.
\end{abstract}

\maketitle

\section{Introduction}

For an integer $B$ with $|B|\ge2$ put
\[
  S(B):=\sum_{m\ \mathrm{squarefree}}\frac1{B^m-1}=\sum_{n\ge1}\frac{2^{\omega(n)}}{B^n},
\]
where $\omega(n)$ is the number of distinct prime factors of $n$ (Lemma~\ref{lem:lambert}). Erd\H{o}s and Graham
\cite[p.~62]{EG80} asked whether $\sum_{m\in A}1/(2^m-1)$ is irrational for every infinite set $A\subseteq\NN$; this
is Erd\H{o}s Problem \#257 \cite{EP257}, and it is open. Erd\H{o}s \cite{Erd48} settled $A=\NN$. For the squarefree
numbers, Duverney and Tachiya \cite[Ex.~1.1]{DT19} proved that $1,S(2),S(4),\dots,S(2^h)$ are linearly independent
over $\QQ$, and their method covers every base that is a power of $2$ (see \cite[\S1]{Kri26}). In an earlier preprint \cite{Kri26} we proved that $1,S(b),S(b^2),\dots$ are linearly
independent for every even $b$. That method needs a prime factor of $b$ dividing the coefficients $2^{\omega(n)}$, so
it gives nothing at odd $b$ \cite[Rem.~6.2]{Kri26}. This paper treats odd bases.

\subsection*{Irrationality: Ringer's theorem}
Irrationality of the single numbers $S(b)$ is not new. Ringer \cite[Cor.~9.1]{Rin26} proves that
$\sum_n2^{\omega(n)}B^{-n}$ is \emph{normal} in base $B$ for every integer $B\ge2$ that is not a power of~$2$. A
normal number is irrational, so $S(b)$ is irrational for every such $b$, \textbf{including $b=3$}. The preprint is
AI-assisted and comes with a Lean development; we have read its statements, not its proofs, and we have not checked the
Lean code. By our reading, his theorem on coefficients with finitely many signed local factors \cite[Thm.~5.1]{Rin26}
also gives normality, hence irrationality, of
\begin{itemize}[leftmargin=2em]
  \item $S(-b)$ for every odd $b\ge3$ (coefficient $(-1)^n2^{\omega(n)}$, local factor $-1,2,2,\dots$ at the prime
    $2$);
  \item every nontrivial combination of $S(b),S(b^p),S(b^{p^2}),\dots$ for one prime $p$, in particular every
    $c_1S(b)+c_2S(b^2)$ (if the coefficient of $S(b)$ vanishes, first replace $b$ by a power of $b$).
\end{itemize}
In each case the coefficient of $b^{-n}$ in the combination is a product of local factors at the primes $p\le r$,
where $r$ is the largest exponent $j$ involved, times $2^{\omega}$ of the rest of $n$, which is the shape his theorem
treats. By our reading, his class consists exactly of the coefficient functions that factor over the primes in this
way, with local factors $H_p$ satisfying $H_p(0)\ne0$ (after the change of base just mentioned). For the combinations
of Theorem~\ref{thm:main} this is in general not so, and the number of primes involved does not decide it. For
example, in $S(b)+c_2S(b^2)+c_3S(b^3)$ the coefficient $G$ has $G(1)G(6)-G(2)G(3)=-c_2c_3$, so it does not factor
when $c_2c_3\ne0$. Adding $c_2c_3S(b^6)$ makes the coefficient sequence multiplicative, and then $G$ factors and the
combination is covered. Conversely, $S(b)+dS(-b^3)$ involves only the exponent $3$, but the sign brings in the prime
$2$: here $G(1)G(6)-G(2)G(3)=4d$, so for $d\ne0$ it does not factor and the case is new. Linear independence of
$1,S(b),S(b^2),S(b^3),\dots$ at odd $b$ does not follow from normality of the individual values, and we did not find
it in \cite{Rin26}.

\subsection*{Results}
\begin{theorem}\label{thm:main}
Let $b\ge3$ be odd and $r\ge1$. Then the numbers
\[
  1,\qquad S(b^j)\ \ (1\le j\le r),\qquad S(-b^j)\ \ (1\le j\le r,\ j\ \text{odd})
\]
are linearly independent over $\QQ$.
\end{theorem}

\begin{corollary}\label{cor:families}
Let $b\ge3$ be odd and $r\ge1$. Then $1,S(b),S(b^2),\dots,S(b^r)$ are linearly independent over $\QQ$, and so are
$1,S(-b),S((-b)^2),\dots,S((-b)^r)$. In particular this holds for $1$, $S(3)$, $S(9),\dots,S(3^r)$ and for
$1$, $S(-3)$, $S(9)$, $S(-27),\dots,S((-3)^r)$.
\end{corollary}

\begin{proof}
The first family is part of the family of Theorem~\ref{thm:main}. So is the second, since $S((-b)^j)=S(b^j)$ for even
$j$ and $S((-b)^j)=S(-b^j)$ for odd $j$.
\end{proof}

Theorem~\ref{thm:main} follows from a criterion for single series, Theorem~\ref{thm:criterion}, together with a
lemma on the coefficients of the combinations (Section~\ref{sec:prelim}). Write $f(n):=2^{\omega(n)}$, and call an
integer \emph{$r$-smooth} if all its prime factors are at most $r$.

\begin{theorem}\label{thm:criterion}
Let $b\ge3$ be odd, $r\ge2$, and let $\Theta:\NN\to\ZZ$ satisfy:
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=3em]
  \item\label{H1} there is a constant $C_\Theta$ with $|\Theta(n)|\le C_\Theta f(n)$ for all $n\ge1$;
  \item\label{H2} $\Theta(Qm)=2^{\#\{p\mid Q:\ p\nmid m\}}\,\Theta(m)$ for all $m\ge1$ and all odd $Q\ge1$ whose prime
    factors all exceed $r$;
  \item\label{H3} there is an $r$-smooth $\sigma\ge1$ with $\gamma:=\Theta(\sigma)\neq0$ and
    $\Theta(\sigma t)=\gamma f(t)$ for every $t\ge1$ without prime factors $\le r$.
\end{enumerate}
Then $\sum_{n\ge1}\Theta(n)b^{-n}$ is irrational.
\end{theorem}

With $\Theta=f$, $r=2$, $\sigma=1$ the theorem gives a proof of the irrationality of $S(b)$ for odd $b\ge3$ that is
independent of \cite{Rin26}. The point of the criterion is that \ref{H1}--\ref{H3} survive the formation of linear
combinations (Lemma~\ref{lem:G}), whereas multiplicativity does not.

\subsection*{\texorpdfstring{The case $b=3$}{The case b=3}}
The main term of the error budget is $s^2b^{-K}K^{O(1)}$, where $s$ is the number of tails used to cancel $K$
digits (Section~\ref{sec:budget}). The array of twinheterodox \cite{tw26a,tw26b} has $s=12^{K/4}$. With it the proof
needs $b>\sqrt{12}=3.46\ldots$, and at $b=3$ the main term grows like $(12/9)^{K/2}$. The array of
Section~\ref{sec:array} is built from signed octagons and has $s=8^{K/4}$. Then the main term is
$(\sqrt8/b)^KK^{O(1)}$, and $\sqrt8=2.83\ldots<3$. At $b=3$ the decay $(\sqrt8/3)^K=0.943^K$ is slow, so the
admissible $K$ is large: $K=760$ for $q=10$ (Table~\ref{tab:K0}). At $b=3$ the irrationality of $S(3)$ and $S(-3)$ is
Ringer's \cite{Rin26}. What is new is the linear independence, e.g.\ of $1,S(3),S(9),S(27)$.

\subsection*{Method}
Suppose $\sum\Theta(n)b^{-n}=\alpha/q$. Then every tail $qT(m)$, $T(m):=\sum_{k\ge1}\Theta(m+k)b^{-k}$, is an integer.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Cancellation} (Sections~\ref{sec:array}--\ref{sec:crt}). We take a signed sum of $s=8^{K/4}$ tails
    starting at points $m_u$ chosen by the Chinese remainder theorem. Its first $K$ digits cancel exactly. This step
    is due to twinheterodox \cite{tw26a,tw26b}: a signed array with vanishing line sums, and a construction in which
    all $m_u+k$ on a common line share one numerator and lose exactly $M$ prime factors on division. We reprove it,
    with three changes. The array is new: it is a product of signed octagons, with $8^{K/4}$ points instead of
    $12^{K/4}$ (Lemma~\ref{lem:array}). It separates the lines at \emph{every} depth $k>K$, because all its chord
    slopes are below $K+1$ (Lemma~\ref{lem:array}(c)). And two extra congruences fix the small prime factors of every
    surviving argument (Lemma~\ref{lem:E}).
  \item \emph{Exact prime shift} (Section~\ref{sec:shift}). One surviving position, at depth $K+\sigma$, carries the
    coefficient $\gamma2^{w}$. Replacing $n$ by $n_t=P_t(n+\rho^*)-\rho^*$, with $P_t$ a product of $t$ primes
    $\equiv1$ modulo the whole modulus, multiplies that argument by $P_t$ and leaves everything else in its residue
    class. So the coefficient becomes exactly $\gamma2^{w+t}$, for $t=0,1,\dots,R$.
  \item \emph{Doubling lemma} (Section~\ref{sec:doubling}). Integrality at each level gives the
    bound $\dist{q\gamma2^{w+t}/b^{K+\sigma}}\le q|\Ord_t|$, where $\Ord_t$ is the rest of the signed sum. If $b$ is odd,
    a nonzero residue modulo $b^{K+\sigma}$ cannot stay within $1/8$ of an integer under $R\approx(K+\sigma)\log_2b$
    doublings. So it suffices to make every $q|\Ord_t|$ at most $1/8$ for one $n$.
  \item \emph{Sieve and budget} (Sections~\ref{sec:sieve}--\ref{sec:budget}). We sample $n$ from a set sifted by
    Brun's pure sieve and bound $\E|\Ord_t|$. The sifted arguments have $\E2^{\omega}\ll\kappa K\log K$, where the
    sieve dimension $\kappa$ is $s$ times a polynomial in $K$, and the budget is $s^2b^{-K}\cdot K^{O(1)}=(\sqrt8/b)^K K^{O(1)}$. Linnik's theorem keeps the
    shift primes small enough. Any fixed exponent and even an ineffective constant suffice.
\end{enumerate}
The method needs $f$ only through \ref{H1}--\ref{H3}. Moving the slot from depth $K+1$ to depth $K+\sigma$ is what
makes linear combinations accessible: for a combination of $S(b^2)$ and $S(b^3)$, say, the coefficient at an
argument $\equiv1$ modulo $D!$ vanishes, and one needs $\sigma=2$ or $3$. Lemma~\ref{lem:slot} shows that some $\sigma\le2r$ always works.

\subsection*{Controls}
Section~\ref{sec:controls} lists rational series and true relations on which any correct proof must fail, and names
the step where ours does. Examples: $\sum b^{-n}$ fails at the doubling step; $\sum\varphi(n)/(b^n-1)$ fails at the
cancellation; periodic coefficients fail at the prime shift; the relation
$\sum_j\lambda(j)2^{\omega(j)}S(b^j)=1/b$ and the identity $S(b)+S(-b)=4\sum_{a\ge1}(-1)^{a-1}S(b^{2^a})$ fail at
the slot lemma; $b=4$ passes the budget but fails at the doubling step; $b=2$ fails at both; and $b=3$ with the
earlier array fails at the budget.

\subsection*{Verification}
Exact-arithmetic checks of the lemmas on toy instances, exhaustive checks of the doubling lemma, and an evaluation of
the explicit budget in ball arithmetic are in the ancillary directory \texttt{anc/}
(Section~\ref{sec:anc}). The proof has not been formalised.

\subsection*{Notation}
$\tau(n)$ is the number of divisors of $n$, $v_p$ the $p$-adic valuation, $\rad(n)$ the product of the primes dividing
$n$, and $\dist{x}$ the distance from $x$ to the nearest integer. The \emph{$D$-smooth part} of $m$ is
$\prod_{p\le D}p^{v_p(m)}$. An integer is \emph{$z$-rough} if all its prime factors exceed $z$. Letters $p$ and
$p_i$ denote primes.

\section{Preliminaries and the reduction to the criterion}\label{sec:prelim}

\begin{lemma}\label{lem:lambert}
For every integer $x$ with $|x|\ge2$, $S(x)=\sum_{m\ge1}f(m)x^{-m}$, with absolute convergence.
\end{lemma}

\begin{proof}
$1/(x^n-1)=\sum_{k\ge1}x^{-nk}$, and regrouping by $m=nk$ is allowed because
$\sum_{n,k}|x|^{-nk}=\sum_m\tau(m)|x|^{-m}<\infty$. The number of squarefree divisors of $m$ is $2^{\omega(m)}$.
\end{proof}

\begin{lemma}\label{lem:factorial}
Let $D\ge2$ and $1\le j\le D/2$. Then $v_p(D!)>v_p(j)$ for every prime $p\le D$. Hence every $m\equiv j\pmod{D!}$ has
the same $D$-smooth part as $j$. Moreover, if $m\equiv j'\pmod{D!}$ for some integer $j'$, then a prime $p\le D$
divides $m$ if and only if it divides $j'$.
\end{lemma}

\begin{proof}
Let $v=v_p(j)$. If $v=0$ then $v_p(D!)\ge1$. If $v\ge1$ then $p^v\le j\le D/2$, so $\lfloor D/p^i\rfloor\ge2$ for
$i\le v$ and $v_p(D!)\ge\sum_{i\le v}\lfloor D/p^i\rfloor\ge2v>v$. Writing $m=j+D!\,x$ gives $v_p(m)=v_p(j)$. The last
claim holds because $p\mid D!$.
\end{proof}

Fix $r\ge1$, integers $c_1,\dots,c_r$, and integers $d_j$ for odd $j\le r$. Put $c_j:=0$ for $j>r$, and $d_j:=0$ for
$j>r$ and for even $j$. Define
\begin{equation}\label{eq:G}
  G(n):=\sum_{j\mid n}c_jf(n/j)+(-1)^n\sum_{j\mid n}d_jf(n/j),\qquad C_G:=\sum_j|c_j|+\sum_j|d_j|.
\end{equation}

\begin{lemma}\label{lem:combination}
For every integer $b\ge2$,
$\sum_{j\le r}c_jS(b^j)+\sum_{j\le r,\ j\text{ odd}}d_jS(-b^j)=\sum_{n\ge1}G(n)b^{-n}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:lambert}, $S(-b^j)=\sum_mf(m)(-1)^mb^{-jm}$, and $(-1)^m=(-1)^{jm}$ for odd $j$. Group the
absolutely convergent double sums by $n=jm$.
\end{proof}

\begin{lemma}\label{lem:G}
Let $r\ge2$. Then $G$ satisfies \ref{H1} with $C_\Theta=C_G$, \ref{H2}, and the identity
\[
  G(\sigma t)=G(\sigma)f(t)\qquad(\sigma\ r\text{-smooth},\ t\ge1\text{ without prime factors}\le r).
\]
\end{lemma}

\begin{proof}
\ref{H1}: $f(n/j)\le f(n)$. \ref{H2}: let $Q$ be odd with all prime factors $>r$. For $j\le r$ we have
$\gcd(j,Q)=1$, so $j\mid Qm$ if and only if $j\mid m$. For such $j$ and $p\mid Q$, $p\mid m/j$ if and only if $p\mid m$,
so $f(Qm/j)=2^{\#\{p\mid Q:\ p\nmid m\}}f(m/j)$. Finally $(-1)^{Qm}=(-1)^m$. For the identity, a divisor $j\le r$ of
$\sigma t$ is coprime to $t$, so it divides $\sigma$, and then $f(\sigma t/j)=f(\sigma/j)f(t)$. Since $2\le r$, $t$ is
odd and $(-1)^{\sigma t}=(-1)^\sigma$.
\end{proof}

\begin{remark}
In \cite[Lemma~5.1]{Kri26} the analogous identity is stated for $t\equiv1\pmod{\prod_{p\le r}p}$. The congruences
used below fix the $D$-smooth part of the slot argument but not its residue modulo $\prod_{p\le r}p$. So the
coprimality version above is the one needed.
\end{remark}

\begin{lemma}[a nonzero slot]\label{lem:slot}
Let $r\ge2$ and $(c,d)\ne0$. Then $G(\sigma)\ne0$ for some $r$-smooth $\sigma\le2r$. The bound $2r$ is sharp for
every $r\ge2$: write $r=2^vm$ with $m$ odd, and put $c_m=d_m=1$, $c_{2^im}=4(-1)^i$ for $1\le i\le v$, and all other
$c_j,d_j=0$. Then $G(n)=0$ for $1\le n<2r$ and $G(2r)=4(-1)^v$. For $r=2$ this is $c_1=d_1=1$, $c_2=-4$, with
$G(1)=G(2)=0$ and $G(4)=-4$.
\end{lemma}

\begin{proof}
\emph{Case A: $c_j\ne d_j$ for some odd $j$.} Let $j$ be the least such; then $j\le r$. All divisors of $j$ are odd and
$(-1)^j=-1$, so $G(j)=\sum_{i\mid j}(c_i-d_i)f(j/i)=c_j-d_j\ne0$, and $\sigma=j$ works.

\emph{Case B: $c_j=d_j$ for all odd $j$.} Put $e_j:=2c_j$ for odd $j$ and $e_j:=c_j$ for even $j$. Then $e\ne0$, since
$e=0$ would force $c=0$ and then $d=0$. For $\sigma=2^ao$ with $a\ge1$ and $o$ odd we have $(-1)^\sigma=1$, and the odd
divisors contribute twice, so
\[
  G(2^ao)=\sum_{j\mid2^ao}e_jf(2^ao/j)=\sum_{o'\mid o}f(o/o')\,h_a(o'),\qquad
  h_a(o'):=\sum_{i=0}^ae_{2^io'}f(2^{a-i}).
\]
Let $o'$ be the least odd number such that the column $(e_{2^io'})_{i\ge0}$ is not identically zero; then $o'\le r$.
For odd $o''<o'$ every $h_a(o'')$ vanishes, so $G(2^ao')=h_a(o')$ for all $a\ge1$. Since $f(1)=1$ and $f(2^k)=2$ for
$k\ge1$,
\[
  h_1(o')=2e_{o'}+e_{2o'},\qquad h_a(o')-h_{a-1}(o')=e_{2^{a-1}o'}+e_{2^ao'}\quad(a\ge2).
\]
Let $A\ge1$ be least with $2^Ao'>r$. If $h_a(o')=0$ for $1\le a\le A$, then $|e_{2^ao'}|=2|e_{o'}|$ for $1\le a\le A$.
If $e_{o'}\ne0$ this contradicts $e_{2^Ao'}=0$. If $e_{o'}=0$ the whole column vanishes, contradicting the choice of
$o'$. Hence $G(2^ao')\neq0$ for some $1\le a\le A$, and $2^ao'\le2^Ao'\le2r$ by minimality of $A$. In both cases
$\sigma$ is $r$-smooth, because $o'\le r$ and $2\le r$.

\emph{Sharpness.} The example is in Case~B with $e_m=2$, $e_{2^im}=4(-1)^i$ $(1\le i\le v)$, and the only nonzero
column is $o'=m$. For odd $n$, $G(n)=\sum_{i\mid n}(c_i-d_i)f(n/i)=0$. For $n=2^ao$ with $a\ge1$ and $o$ odd,
$G(n)=f(o/m)h_a(m)$ if $m\mid o$ and $G(n)=0$ otherwise. If $v\ge1$, then $h_1(m)=4-4=0$ and
$h_a(m)-h_{a-1}(m)=4(-1)^{a-1}+4(-1)^a=0$ for $2\le a\le v$, so $h_a(m)=0$ for $a\le v$, and
$h_{v+1}(m)=h_v(m)+e_{2^vm}=4(-1)^v$. If $v=0$, then $h_1(m)=2e_m=4$. Hence $G(n)\ne0$ forces $2^{v+1}m=2r\mid n$, and
$G(2r)=4(-1)^v$.
\end{proof}

When $d=0$ one can simply take $\sigma=j_0:=\min\{j:c_j\neq0\}\le r$, since then $G(j_0)=c_{j_0}$. For
$2\le r\le18$, an exact rank computation confirms that $\sigma\le2r$ always suffices
(\texttt{anc/wc/lemmaJ\_check.py}), and the sharpness examples are checked exactly
(\texttt{anc/wc/slot\_sharp\_check.py}).

\begin{proof}[Proof of Theorem~\ref{thm:main}, assuming Theorem~\ref{thm:criterion}]
Suppose $c_0+\sum_jc_jS(b^j)+\sum_{j\text{ odd}}d_jS(-b^j)=0$ with rational coefficients. Clearing denominators we may
assume they are integers, and adding zero coefficients we may assume $r\ge2$. If $(c,d)=0$ then $c_0=0$. Otherwise
Lemma~\ref{lem:combination} gives $\sum_nG(n)b^{-n}=-c_0\in\QQ$. Lemmas~\ref{lem:G} and~\ref{lem:slot} show that
$\Theta=G$ satisfies \ref{H1}--\ref{H3}, with $\sigma\le2r$ and $\gamma=G(\sigma)$. This contradicts
Theorem~\ref{thm:criterion}.
\end{proof}

\section{The signed array}\label{sec:array}

Throughout, $K=8\nu$ with $\nu\ge1$, and
\[
  s:=8^{K/4}=64^{\nu},\qquad J:=K+K^2,\qquad \Gamma:=10(J+1).
\]
Then $\Gamma\ge84K+43$, since $10K^2-74K-33>0$ for $K\ge8$.

\subsection{Two signed octagons}
A \emph{signed block} is a finite set of triples $(U,V,e)$ with integers $U\ge0$, $V$ and signs $e\in\{\pm1\}$, whose
$U$-coordinates are pairwise distinct. An integer $k$ is a \emph{zero slope} of the block if
$\sum_{kU-V=c}e=0$ for every integer $c$. The \emph{chord slopes} of the block are the numbers $(V-V')/(U-U')$ for
two distinct triples.

Let $P_0,\dots,P_7$ be the vertices
\[
  (1,10),\ (10,1),\ (10,-1),\ (1,-10),\ (-1,-10),\ (-10,-1),\ (-10,1),\ (-1,10)
\]
of an octagon in the $(x,y)$-plane, and give $P_i$ the sign $(-1)^i$. A line in one of the directions $(1,0)$,
$(0,1)$, $(1,1)$, $(1,-1)$ that meets this set meets exactly two vertices, and their indices have opposite parity: the
pairs are $\{0,7\}$, $\{1,6\}$, $\{2,5\}$, $\{3,4\}$ ($y$ constant), $\{0,3\}$, $\{1,2\}$, $\{4,7\}$, $\{5,6\}$
($x$ constant), $\{0,5\}$, $\{1,4\}$, $\{2,3\}$, $\{6,7\}$ ($x-y$ constant) and $\{0,1\}$, $\{2,7\}$, $\{3,6\}$,
$\{4,5\}$ ($x+y$ constant). So the signed
sum over every such line is $0$. The injective linear map $(x,y)\mapsto(x+2y,6y)$ sends these four directions to
$(1,0)$, $(2,6)$, $(3,6)$ and $(-1,-6)$, so it sends the lines to the fibres of $(U,V)\mapsto kU-V$ for
$k=0,3,2,6$ respectively. Translating the image by $(21,60)$ (the image of $P_4$ is $(-21,-60)$, and $P_4$ has sign
$+1$) gives the block
\[
  \begin{aligned}
  \cO:\quad&(0,0)^+,\ (2,0)^-,\ (9,54)^-,\ (13,66)^+,\\
  &(29,54)^+,\ (33,66)^-,\ (40,120)^-,\ (42,120)^+,
  \end{aligned}
\]
where $(U,V)^\pm$ stands for $(U,V,\pm1)$. Let $\cOm$ be its mirror image $\{(U,7U-V,e):(U,V,e)\in\cO\}$:
\[
  \begin{aligned}
  \cOm:\quad&(0,0)^+,\ (2,14)^-,\ (9,9)^-,\ (13,25)^+,\\
  &(29,149)^+,\ (33,165)^-,\ (40,160)^-,\ (42,174)^+.
  \end{aligned}
\]

\begin{lemma}[octagon blocks]\label{lem:blocks}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
  \item $\cO$ and $\cOm$ are signed blocks with $U$-coordinates $0,2,9,13,29,33,40,42$. Both contain $(0,0,+1)$, and
    every triple satisfies $0\le V\le7U$.
  \item The integers $0,2,3,6$ are zero slopes of $\cO$, and $1,4,5,7$ are zero slopes of $\cOm$.
  \item Every chord slope of $\cO$ lies in $[-\frac34,\frac{54}7]$, and every chord slope of $\cOm$ lies in
    $[-\frac57,\frac{31}4]$. In particular every chord slope of either block is less than $8$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is read off the lists; for $\cOm$ note that $0\le V\le7U$ is equivalent to $0\le7U-V\le7U$. (ii) for $\cO$ was
shown above; translation does not change zero slopes. Since $kU-(7U-V)=-((7-k)U-V)$, the fibres of slope $k$ of
$\cOm$ are the mirror images of the fibres of slope $7-k$ of $\cO$, which gives (ii) for $\cOm$. (iii) Order the
triples of $\cO$ by $U$. The slopes between consecutive triples are $0,\frac{54}7,3,-\frac34,3,\frac{54}7,0$. The slope
of any chord is a weighted mean of the consecutive slopes between its endpoints, so it lies in
$[-\frac34,\frac{54}7]$. Mirroring sends a chord slope $\varsigma$ to $7-\varsigma$, which gives the interval for $\cOm$.
\end{proof}

\subsection{The array}
For $0\le p<K/4$ write $p=2i$ or $p=2i+1$ with $0\le i<\nu$, put $\ell_p:=8i$, and let the \emph{block at place
$p$} be $\cO$ if $p$ is even and $\cOm$ if $p$ is odd. A \emph{point} is a choice of one triple $(U_p,V_p,e_p)$ from
the block at each place $p$. To a point we attach
\[
  u:=\sum_{p<K/4}U_p\Gamma^p,\qquad v_u:=\sum_{p<K/4}\bigl(V_p+(\ell_p+1)U_p\bigr)\Gamma^p,\qquad
  \varepsilon_u:=\prod_{p<K/4}e_p .
\]
We call $U_p$ and $V_p+(\ell_p+1)U_p$ the \emph{$u$-digit} and the \emph{$v$-digit} at place $p$. Let $\cU$ be the set of
the numbers $u$. The shear by $\ell_p+1$ moves the zero slopes of the block at place $p$ to $\ell_p+1+\{0,2,3,6\}$
for even $p$ and $\ell_p+1+\{1,4,5,7\}$ for odd $p$. The two places $2i$, $2i+1$ together cover the slopes
$8i+1,\dots,8i+8$ exactly once.

\begin{lemma}[octagon array]\label{lem:array}
The set $\cU$ has $s=8^{K/4}$ elements, and:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.5em]
  \item $0\in\cU$, $v_0=0$, $\varepsilon_0=+1$, and $0\le v_u\le Ku$ and $u<\Gamma^{K/4}$ for all $u\in\cU$;
  \item for every $1\le k\le K$ and every integer $c$, $\sum_{u\in\cU:\ ku-v_u=c}\varepsilon_u=0$;
  \item every chord slope $(v_u-v_w)/(u-w)$, $u\ne w$, is less than $K+1$. Hence for every real $k\ge K+1$, and in
    particular for every integer $k>K$, the map $u\mapsto ku-v_u$ is injective on $\cU$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The $u$-digits lie in $[0,42]$ and $42<\Gamma$, and distinct triples of a block have distinct $U$. So the map
from points to $u$ is injective, $\#\cU=8^{K/4}=s$, and $u\le42(\Gamma^{K/4}-1)/(\Gamma-1)<\Gamma^{K/4}$. The point
that chooses $(0,0,+1)$ at every place gives $u=0$, $v_0=0$, $\varepsilon_0=+1$. By
Lemma~\ref{lem:blocks}(i), $0\le V_p+(\ell_p+1)U_p\le(\ell_p+8)U_p\le KU_p$, because $\ell_p\le K-8$. Summing over the
places gives $0\le v_u\le Ku$.

(b) Fix $1\le k\le K$. The signed fibre sum at $c$ is the coefficient of $z^c$ in the Laurent polynomial
$\Phi_k(z):=\sum_{u\in\cU}\varepsilon_uz^{ku-v_u}$. Since points correspond bijectively to elements of $\cU$, and
$ku-v_u=\sum_p\bigl((k-\ell_p-1)U_p-V_p\bigr)\Gamma^p$,
\[
  \Phi_k(z)=\prod_{p<K/4}\ \sum_{(U,V,e)}e\,z^{\Gamma^p((k-\ell_p-1)U-V)},
\]
the inner sum running over the block at place $p$. Write $k=8i+j$ with $0\le i<\nu$ and $1\le j\le8$. At the places
$p=2i,2i+1$ we have $k-\ell_p-1=j-1\in\{0,\dots,7\}$, and by Lemma~\ref{lem:blocks}(ii) $j-1$ is a zero slope of $\cO$
or of $\cOm$. For that place the inner sum is $\sum_ce'_cZ^{c}$ with $Z=z^{\Gamma^p}$, where $e'_c$ is a signed fibre
sum of the block at slope $j-1$, so it vanishes. Hence $\Phi_k=0$.

(c) Let $u\ne w$ be given by points $(U_p,V_p,e_p)$ and $(U'_p,V'_p,e'_p)$, and let $j$ be the highest place with
$U_j\ne U'_j$. By symmetry we may assume $U_j>U'_j$. Above $j$ the two points choose the same triples, so their
digits agree there. The $u$-digits lie in $[0,42]$ and the $v$-digits in $[0,42K]$, by (a). Hence
$u-w\ge\Gamma^j-42(\Gamma^j-1)/(\Gamma-1)>0$. Put
\begin{gather*}
  \Delta:=(K+1)(u-w)-(v_u-v_w)=\sum_{p\le j}\delta_p\Gamma^p,\\
  \delta_p:=(K-\ell_p)(U_p-U'_p)-(V_p-V'_p).
\end{gather*}
Since also $\delta_p=(K+1)(U_p-U'_p)$ minus the difference of the $v$-digits at place $p$, the digit bounds give
$|\delta_p|\le(K+1)\cdot42+42K=42(2K+1)$ for $p<j$. At the top place,
$\delta_j=(U_j-U'_j)\bigl(K-\ell_j-\varsigma\bigr)$, where $\varsigma:=(V_j-V'_j)/(U_j-U'_j)$ is a chord slope of the
block at place $j$. By Lemma~\ref{lem:blocks}(iii), $\varsigma<8\le K-\ell_j$. So $\delta_j$ is a positive integer, and
$\delta_j\ge1$. Since $42(2K+1)\le\Gamma-1$,
\[
  \Delta\ge\Gamma^j-42(2K+1)\,\frac{\Gamma^j-1}{\Gamma-1}>0 .
\]
So $(v_u-v_w)/(u-w)<K+1$. For real $k\ge K+1$ this gives $k(u-w)-(v_u-v_w)\ge\Delta>0$, so $ku-v_u\ne kw-v_w$.
\end{proof}

In the proof of (c) the shear does the work: at the top differing place the local chord slope is below $8$, while
$K-\ell_j\ge8$, so $K+1$ exceeds every chord slope of the array. The bound $\Gamma\ge84K+43$ is
not sharp. For $K=8$ and $16$ every chord slope is already below $K+1$ for $109\le\Gamma\le2000$ and
$251\le\Gamma\le2500$ (the ranges searched), and the
exact largest chord slopes at $\Gamma=10(J+1)$ are $8.77$, $16.75$ and $24.75$ for $K=8,16,24$
(\texttt{anc/ref\_o/}).

\begin{remark}[the size of the octagon]\label{rem:c}
For an integer $c\ge2$ let $\cO_c$ and $\cOm_c$ be built in the same way from the octagon with vertices $(1,c)$,
$(c,1)$, $(c,-1)$, $(1,-c)$, $(-1,-c)$, $(-c,-1)$, $(-c,1)$, $(-1,c)$, so that $\cO=\cO_{10}$ and $\cOm=\cOm_{10}$. The proof of
Lemma~\ref{lem:array} uses only Lemma~\ref{lem:blocks}, and part (iii) is the delicate one: it fails for every
$c\le9$. For
$c=8$ the chord from the image of $(c,-1)$ to that of $(-c,1)$ has slope $-6/(c-2)=-1$ in $\cO_8$, hence slope $8$
in $\cOm_8$. For $c=9$ the chord from the image of $(c,1)$ to that of $(-1,c)$ has slope $6(c-1)/(c-3)=8$ in $\cO_9$.
For $4\le c\le7$ some block has an integer chord slope in $[8,18]$, and for $c\le3$ two vertices share a column.
For every $c\ge4$ the $U$-coordinates of $\cO_c$ are $0,2,c-1,c+3,3c-1,3c+3,4c,4c+2$, and the slopes between
consecutive triples are $0,\frac{6(c-1)}{c-3},3,-\frac6{c-2},3,\frac{6(c-1)}{c-3},0$. As in the proof of
Lemma~\ref{lem:blocks}(iii), the largest chord slope is therefore $6(c-1)/(c-3)$ in $\cO_c$ and $7+6/(c-2)$ in
$\cOm_c$. Both are less than $8$ exactly when $c\ge10$, so part (iii) holds for every $c\ge10$. The cases
$10\le c\le60$ were also checked in full (\texttt{anc/b3/octagon.py}, \texttt{anc/ref\_o/ref\_o\_check.py}). An integer
chord slope $w\ge8$ is fatal. Suppose it occurs in the block at one of the last two places $2\nu-2$, $2\nu-1$ (both
have $\ell_p=K-8$; the block is $\cO_c$ at the first and $\cOm_c$ at the second). Then the two points of the array
that differ only at that place have chord slope $w+K-7>K$. So their projections coincide at $k=w+K-7$, and (c)
fails. In the proof above this is the case $\delta_j\le0$, with $\delta_j=0$ exactly when $w=8$. For $c=8$ the bad
chord is in $\cOm_8$ (place $2\nu-1$), for $c=9$ it is in $\cO_9$ (place $2\nu-2$), and in both cases the collision is
at $k=K+1$ (checked for $K=8,16$ in \texttt{anc/ref\_o/}).
\end{remark}

\begin{remark}[the earlier array]\label{rem:dodecagon}
The array of twinheterodox \cite[Lemma~4]{tw26a}, \cite[Lemma~2]{tw26b} is a product of the same kind. Each block of
four slopes $\ell+1,\dots,\ell+4$ consists of the signed subset sums of four vectors $(x,k_0x)$, reduced by cancelling
equal pairs, and has $12$ points (we call it the \emph{dodecagon array}, as in \texttt{anc/}). So it has
$s=12^{K/4}$ points, and $u<\Gamma^{K/2}$. It also has properties (a) and (b). For property (c) the argument of
Lemma~\ref{lem:array}(c) does not apply, since its integer chord slopes reach $K$; we checked (c) only numerically, for
$K=4,8,12$ (\texttt{anc/legacy/}). [Numerical] The proof given here does not use this array or this claim. With it, and with $\Gamma^{K/2}$ in place of $\Gamma^{K/4}$ in \eqref{eq:D}, the proof below
works for $b>\sqrt{12}$, that is for odd $b\ge5$, because the budget
depends on the array through $s^2$ (Remark~\ref{rem:arrays}). The octagon blocks have $8$ points per $4$ slopes, so
they replace $12^{K/2}$ by $8^{K/2}$. This also lowers the admissible $K$ at $b\ge5$. At $b=5$, for $q=10$, $10^6$
and $10^{100}$, the least admissible $K$ drops from $96$, $132$, $744$ with the earlier array to $56$, $80$, $480$
with the octagon array, with the same constants (\texttt{anc/ref\_budget/}).
\end{remark}

\section{The Chinese remainder construction}\label{sec:crt}

Keep the notation of Section~\ref{sec:array}. Let $k_1\ge J$ be an integer, fixed in Section~\ref{sec:budget}, and put
\begin{equation}\label{eq:D}
  D:=4(k_1+1)(1+\Gamma^{K/4})+4(1+K\Gamma^{K/4}),\qquad A:=D!,\qquad M:=s^2.
\end{equation}
By Lemma~\ref{lem:array}(a), for $u,w\in\cU$ and $1\le k\le k_1$,
\begin{equation}\label{eq:Nsmall}
  |k(u-w)-v_u+v_w|\le(k+K)\Gamma^{K/4}<D,
\end{equation}
and $D>4J$ and $D>3k_1$.

\begin{lemma}[after {\cite[Lemma~3]{tw26b}}]\label{lem:crt}
Reserve $sM=s^3$ distinct primes in $(D,2D]$, $M$ of them for each $u\in\cU$. Let $N_0$ be $A$ times their product and
$Z:=N_0^4$. Assume
\begin{equation}\label{eq:C1}
  s\ge2K(\log\log Z+5),\qquad 3D/(5\log D)\ge s^3. \tag{C1}
\end{equation}
Then there exist an integer $a\equiv1\pmod A$ with $Z<a\le2Z$ and, for each $u\in\cU$, a residue class $\tau_u$ modulo
$\rad(q_u)$, where
\[
  q_u:=a+Au,\qquad \beta_u:=Av_u,\qquad \rho_{u,k}:=kq_u-\beta_u=ka+A(ku-v_u),
\]
with the following properties. Let $W_0:=\prod_{u\in\cU}q_u\rad(q_u)$, and let $\cC_0$ be the set of integers
$n>\max\beta_u$ such that, for every $u$, $q_u\mid n-\beta_u$ and $m_u(n):=(n-\beta_u)/q_u\equiv\tau_u\pmod{\rad
q_u}$. This is a residue class modulo $W_0$ (intersected with $n>\max\beta_u$). For $n\in\cC_0$ we have
$m_u(n)+k=(n+\rho_{u,k})/q_u$, and:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.5em,start=0]
  \item every prime factor of every $q_u$ exceeds $D$; the $q_u$ are pairwise coprime and odd; $q_u\le3Z$, so
    $\log W_0\le2s\log(3Z)$; and $\log N_0\le D\log D+s^3\log(2D)$;
  \item for $1\le k\le K$, $\rho_{u,k}$ depends only on $k$ and $ku-v_u$, and exactly $M$ of the prime factors of
    $q_u$ do not divide $m_u(n)+k$;
  \item for $K<k\le k_1$, $\gcd(m_u(n)+k,W_0)=1$; and the numbers $\rho_{u,k}$ $(u\in\cU,\ K<k\le k_1)$ are pairwise
    distinct;
  \item for every $k>K$,
    \[
      \#\{p\mid W_0:\ p\mid m_u(n)+k\}\le[k>D]\,\frac{(K+1)\log k}{\log D}+[k>k_1]\,s\Bigl(1+\frac{\log2k}{\log
      D}\Bigr).
    \]
\end{enumerate}
\end{lemma}

\begin{proof}
By \cite[Cor.~3]{RS62}, $\pi(2D)-\pi(D)>3D/(5\log D)\ge s^3$, so the reserved primes exist. By the Chinese remainder
theorem there is a class $a_0$ modulo $N_0$ with $a_0\equiv1\pmod A$ and $a_0\equiv-Au\pmod\varpi$ for every prime
$\varpi$ reserved for $u$. Let $\cA:=\{a\in(Z,2Z]:a\equiv a_0\ (N_0)\}$, so $\#\cA\ge Z/N_0-1$.

For every $a\in\cA$: all prime factors of $q_u\equiv1\pmod{D!}$ exceed $D$, and $q_u$ is odd. A common prime factor of
$q_u,q_w$ ($u\ne w$) would divide $A(u-w)$, which is impossible because it exceeds $D>|u-w|$. A prime $\varpi$ reserved
for $u$ divides $q_u$. A prime reserved for $w\ne u$ does not, since $q_u\equiv A(u-w)\not\equiv0$ modulo it. So
$\omega(q_u)=M+e_u$, where $e_u$ is the number of prime factors of $q_u$ not dividing $N_0$. Also
$q_u\le2Z+A\Gamma^{K/4}\le3Z$, which gives the bounds in (0); $\log N_0\le\log D!+s^3\log2D$.

\emph{Choice of $a$.} For a prime $p\nmid N_0$ the condition $p\mid a+Au$ is one class modulo $pN_0$, so it holds for
at most $Z/(pN_0)+1$ elements of $\cA$, a proportion at most $1/p+4N_0/Z$. At most four prime factors of
$q_u\le3Z$ exceed $Z^{1/4}$. By the explicit Mertens bound $\sum_{p\le y}1/p<\log\log y+1$ $(y\ge3)$, which follows
from \cite[Thm.~5]{RS62} for $y\ge286$ and from a direct computation for $3\le y<286$ (\texttt{anc/mertens\_small.py}),
the average of $e_u$ over $\cA$ is at most $\log\log Z+5$. Choose $a\in\cA$ with
$\sum_ue_u\le s(\log\log Z+5)$. Then \eqref{eq:C1} gives $Ke_u\le M/2$ for every $u$.

\emph{Choice of $\tau_u$.} Since $Ke_u\le M+e_u=\omega(q_u)$, we can assign to each $k\in[1,K]$ a set of $e_u$ prime
factors of $q_u$, the sets disjoint. Let $\tau_u\equiv-k$ modulo the primes assigned to $k$, and $\tau_u\equiv0$
modulo the unassigned primes of $q_u$. For $n\in\cC_0$ and a prime $\varpi\mid q_u$ we then have
$m_u(n)\equiv-k'(\varpi)\pmod\varpi$, where $k'(\varpi)\in\{0\}\cup[1,K]$ is the index assigned to $\varpi$ ($0$ if
unassigned).

(1) $\rho_{u,k}=ka+A(ku-v_u)$. For $1\le k\le K$, $\varpi\mid m_u(n)+k$ if and only if $\varpi\mid k-k'(\varpi)$. Since
$|k-k'(\varpi)|\le K<\varpi$, this happens exactly for the $e_u$ primes assigned to $k$. So exactly
$\omega(q_u)-e_u=M$ prime factors of $q_u$ do not divide $m_u(n)+k$.

(2), (3), own primes. For $\varpi\mid q_u$ and $k>K$, $m_u(n)+k\equiv k-k'(\varpi)$ with $k-k'(\varpi)\ge1$. If
$k\le D$ then $k-k'(\varpi)\in[1,D]$, so $\varpi\nmid m_u(n)+k$ because $\varpi>D$. If $k>D$, such $\varpi$ divide
$\prod_{j=0}^K(k-j)<k^{K+1}$, and there are fewer than $(K+1)\log k/\log D$ of them.

(2), (3), other primes. Let $\varpi\mid q_w$ with $w\ne u$. Then $n\equiv\beta_w=Av_w$ and $a\equiv-Aw$ modulo
$\varpi$, so $n+\rho_{u,k}\equiv A\,N\pmod\varpi$ with $N:=k(u-w)-v_u+v_w$. Since $\varpi\nmid Aq_u$, we get
$\varpi\mid m_u(n)+k$ if and only if $\varpi\mid N$. For $k>K$, $N\ne0$ by Lemma~\ref{lem:array}(c). For $k\le k_1$,
$0<|N|<D<\varpi$ by \eqref{eq:Nsmall}, so $\varpi\nmid N$. For $k>k_1$, $|N|\le(k+K)\Gamma^{K/4}<2kD$, so at most
$1+\log(2k)/\log D$ primes $>D$ divide $N$, for each of the fewer than $s$ indices $w$.

Distinctness in (2): $\rho_{u,k}\equiv k\pmod A$, and $K<k\le k_1<A$, so different $k$ give different $\rho$. For
equal $k$, $\rho_{u,k}-\rho_{w,k}=A(k(u-w)-v_u+v_w)\ne0$ by Lemma~\ref{lem:array}(c).
\end{proof}

\begin{lemma}[two extra congruences]\label{lem:E}
Let $\cC:=\cC_0\cap\{n\equiv-K\pmod A\}$. This is a nonempty residue class modulo $AW_0$ (intersected with
$n>\max\beta_u$), and:
\begin{enumerate}[label=\textup{(E\arabic*)},leftmargin=3em]
  \item for $n\in\cC$, $u\in\cU$ and $k\ge1$, $m_u(n)+k\equiv k-K\pmod A$. Hence, for $K<k\le J$, the $D$-smooth part
    of $m_u(n)+k$ equals that of $k-K$; and for every $k>K$, a prime $p\le D$ divides $m_u(n)+k$ if and only if
    $p\mid k-K$;
  \item if $P\equiv1\pmod{AW_0}$, $n\in\cC$ and $\rho\in\ZZ$ with $P(n+\rho)-\rho>\max\beta_u$, then
    $P(n+\rho)-\rho\in\cC$.
\end{enumerate}
\end{lemma}

\begin{proof}
All prime factors of $W_0$ exceed $D$, so $\gcd(A,W_0)=1$ and $\cC$ is a class modulo $AW_0$. (E1): $q_um_u(n)=
n-\beta_u\equiv-K$ and $q_u\equiv1\pmod A$, so $m_u(n)\equiv-K$. For $K<k\le J$ we have $1\le k-K\le K^2\le D/2$, and
Lemma~\ref{lem:factorial} applies. (E2): $P(n+\rho)-\rho-n=(P-1)(n+\rho)\equiv0\pmod{AW_0}$.
\end{proof}

\section{The exact prime shift}\label{sec:shift}

In addition to the data above, fix an $r$-smooth $\sigma$ with $K+\sigma\le J$ and $\sigma\le D/2$, and an integer
$R\ge1$ (it is fixed in Section~\ref{sec:doubling}, before $k_1$ and $D$ are chosen). The \emph{slot} is the pair $(u,k)=(0,K+\sigma)$; note $q_0=a$ and $\beta_0=0$. Put
\[
  \rho^*:=\rho_{0,K+\sigma}=(K+\sigma)a,\qquad m^*(n):=m_0(n)+K+\sigma=\frac{n+\rho^*}{a}.
\]
Define $H_1:=AW_0$, let $p_i$ be the least prime $\equiv1\pmod{H_i}$, and put $H_{i+1}:=H_ip_i$ for $1\le i\le R$.
Let $P_t:=p_1\cdots p_t$ ($P_0=1$) and
\[
  W:=H_{R+1}=AW_0P_R,\qquad n_t:=P_t(n+\rho^*)-\rho^*\quad(0\le t\le R).
\]

\begin{lemma}\label{lem:shift}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.5em]
  \item The $p_i$ are distinct primes exceeding $H_1$, none divides $AW_0$, and $P_t\equiv1\pmod{AW_0}$.
  \item There is a residue class $n_0$ modulo $W$, contained in $\cC$ modulo $AW_0$, such that every $n\equiv
    n_0\pmod W$ with $n>\max\beta_u$ satisfies, for all $0\le t\le R$: $n_t\in\cC$; $m^*(n_t)=P_t\,m^*(n)$;
    $p_i\nmid m^*(n)$ for $1\le i\le R$; and $p_i\nmid m_u(n_t)+k$ for all $1\le i\le R$, $u\in\cU$ and $K<k\le k_1$
    with $(u,k)\neq(0,K+\sigma)$.
  \item Let $L$ and $c_L$ be constants such that the least prime $\equiv1\pmod H$ is at most $c_LH^L$ for all
    $H\ge2$ (Linnik's theorem). If $\log H_1\ge\log c_L$, then $\log W\le(L+2)^R\log H_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $p_i\equiv1\pmod{H_i}$, $H_1\mid H_i$, and $p_i>H_i\ge H_1p_1\cdots p_{i-1}$.

(b) By (a) and (E2) with $P=P_t$ and $\rho=\rho^*$, $n_t\in\cC$ whenever $n\in\cC$. The identity
$n_t+\rho^*=P_t(n+\rho^*)$ gives $m^*(n_t)=P_tm^*(n)$. It remains to choose $n$ modulo each $p_i$. Since $p_i\nmid a$,
$p_i\mid m^*(n)$ if and only if $n\equiv-\rho^*\pmod{p_i}$. Now consider $L(n):=m_u(n_t)+k=(P_tn+(P_t-1)\rho^*+
\rho_{u,k})/q_u$ with $K<k\le k_1$ and $(u,k)\ne(0,K+\sigma)$. If $t\ge i$ then $p_i\mid P_t$ and
$L(n)\equiv(\rho_{u,k}-\rho^*)/q_u\pmod{p_i}$, independently of $n$. Here $\rho_{u,k}-\rho^*\neq0$ by
Lemma~\ref{lem:crt}(2), the slot being one of the pairs there since $K<K+\sigma\le J\le k_1$. Moreover
$|\rho_{u,k}-\rho^*|\le kq_u+AKu+(K+\sigma)a\le(k_1+2K+\sigma)\max_wq_w<A\,W_0=H_1<p_i$. So $p_i\nmid L(n)$ for every
$n$. If $t<i$ then $P_t$ and $q_u$ are units modulo $p_i$, and $L(n)\equiv0$ for exactly one class of $n$ modulo $p_i$.
In all, at most $1+Rsk_1<p_i$ classes modulo $p_i$ are excluded. Choose a remaining class $c_i$ for each $i$, and let
$n_0$ be the class modulo $W$ that lies in $\cC$ modulo $AW_0$ and is $\equiv c_i\pmod{p_i}$. The moduli are pairwise
coprime by (a).

(c) $\log H_{i+1}=\log H_i+\log p_i\le(L+1)\log H_i+\log c_L\le(L+2)\log H_i$, because $\log H_i\ge\log H_1\ge\log
c_L$.
\end{proof}

Only the condition $n\not\equiv-\rho^*\pmod{p_i}$ is needed for the slot. The other exclusions are used in the sieve.
Arguments with $k>k_1$ are not controlled modulo the $p_i$, and up to $R$ of the $p_i$ may divide such an argument.

Linnik's theorem \cite{Lin44a,Lin44b} provides such $L$ and $c_L$. The admissible exponent $L=5.5$ is due to
Heath-Brown \cite{HB92}. Xylouris obtained $L=5.18$ \cite{Xyl11a} and, in his thesis, $L=5$ \cite{Xyl11b}. For the
qualitative argument \emph{any} fixed $L$ suffices, and $c_L$ may even be ineffective. The reason is that $\log
H_1\ge\log A\to\infty$ with $K$, so the condition $\log H_1\ge\log c_L$ holds for all large $K$.

\begin{corollary}[slot value]\label{cor:slot}
Assume \ref{H2} and \ref{H3}, and let $\sigma,\gamma$ be as in \ref{H3}. For $n\equiv n_0\pmod W$, $n>\max\beta_u$,
write $m^*(n)=\sigma\,m^\flat(n)$ and $w(n):=\omega(m^\flat(n))$. Then $m^\flat(n)$ has no prime factor $\le D$, and
$\Theta(m^*(n_t))=\gamma\,2^{w(n)+t}$ for $0\le t\le R$.
\end{corollary}

\begin{proof}
By (E1) at $n$, $m^*(n)\equiv\sigma\pmod A$. Since $\sigma\le D/2$, Lemma~\ref{lem:factorial} shows that the
$D$-smooth part of $m^*(n)$ is $\sigma$. So $\Theta(m^*(n))=\gamma2^{w(n)}$ by \ref{H3} ($r<D$). $P_t$ is odd, its
prime factors exceed $H_1>r$, and none of them divides $m^*(n)$. By \ref{H2},
$\Theta(m^*(n_t))=\Theta(P_tm^*(n))=2^t\Theta(m^*(n))$.
\end{proof}

\section{Integrality and the doubling lemma}\label{sec:doubling}

From now on assume, for contradiction, that $\Theta$ satisfies \ref{H1}--\ref{H3} and $\sum_n\Theta(n)b^{-n}=\alpha/q$
with $\alpha\in\ZZ$, $q\ge1$. For $m\ge0$ put $T(m):=\sum_{k\ge1}\Theta(m+k)b^{-k}$. Then
\[
  qT(m)=\alpha b^m-q\sum_{j\le m}\Theta(j)b^{m-j}\in\ZZ.
\]
Let $B:=b^{K+\sigma}$ and $R:=\lceil\log_2B\rceil$, so that $2^{R+3}>B$.

\begin{lemma}[cancellation]\label{lem:cancel}
For $n\equiv n_0\pmod W$, $n>\max\beta_u$, and $0\le t\le R$,
\[
  \frac{q\gamma2^{w(n)+t}}{B}+q\Ord_t(n)\in\ZZ,
\]
where
\[
  \Ord_t(n):=\sum_{u\in\cU}\ \sum_{\substack{k>K\\(u,k)\ne(0,K+\sigma)}}\varepsilon_u\,\Theta(m_u(n_t)+k)\,b^{-k}.
\]
\end{lemma}

\begin{proof}
$\sum_u\varepsilon_uqT(m_u(n_t))$ is an integer, and the double series converges absolutely by \ref{H1}. Fix $1\le
k\le K$ and an integer $c$, and let $u$ run over the fibre $\{ku-v_u=c\}$. All these $u$ share
$\rho:=\rho_{u,k}=ka+Ac$, and $q_u(m_u(n_t)+k)=n_t+\rho$. Since $n_t\in\cC_0$, Lemma~\ref{lem:crt}(1) shows that
exactly $M$ prime factors of $q_u$ do not divide $m_u(n_t)+k$. As $q_u$ is odd with prime factors $>D>r$, \ref{H2}
gives $\Theta(n_t+\rho)=2^M\Theta(m_u(n_t)+k)$. So $\Theta(m_u(n_t)+k)=2^{-M}\Theta(n_t+\rho)$ is constant on the
fibre, and the signed sum over the fibre vanishes by Lemma~\ref{lem:array}(b). The slot term is
$\varepsilon_0\Theta(m^*(n_t))b^{-K-\sigma}=\gamma2^{w(n)+t}/B$ by Corollary~\ref{cor:slot}.
\end{proof}

\begin{lemma}[doubling]\label{lem:doubling}
Let $B\ge3$, let $x$ be an integer with $B\nmid x$, and let $R\ge0$ with $2^{R+3}>B$. Then
$\dist{2^tx/B}>1/8$ for some $0\le t\le R$. The condition on $R$ cannot be weakened: if $2^{R+3}<B$ then $x=1$
has $\dist{2^t/B}\le1/8$ for all $0\le t\le R$.
\end{lemma}

\begin{proof}
Let $y_t\in(-\frac12,\frac12]$ with $2^tx/B-y_t\in\ZZ$, and suppose $|y_t|\le1/8$ for all $t\le R$. Then $2y_t-y_{t+1}$
is an integer of absolute value at most $3/8$, so $y_{t+1}=2y_t$, and $|y_0|=2^{-R}|y_R|\le2^{-R-3}<1/B$. But $y_0=c/B$
with $c\equiv x\pmod B$, and $c\ne0$ since $B\nmid x$; so $|y_0|\ge1/B$, a contradiction. If $2^{R+3}<B$, then
$2^t/B\le2^{R}/B<1/8$ for $t\le R$.
\end{proof}

For odd $B$, $2^{R+3}=B$ is impossible, so the least admissible $R$ is $\lceil\log_2B\rceil-3$. For all odd
$B=b^{K+1}\le2\cdot10^6$ and all odd $B\le20001$ an exhaustive search over all nonzero residues confirms this value
(\texttt{anc/doubling\_check.py}, \texttt{anc/reproof\_ds/doubling\_reproof.py}). We use the larger value
$R=\lceil\log_2B\rceil$. The sharp value would shrink the Linnik bound of Lemma~\ref{lem:shift}(c) by a factor
$(L+2)^3$ in the exponent, which is not needed.

\begin{corollary}\label{cor:goal}
If $B>q|\gamma|$, then no $n\equiv n_0\pmod W$, $n>\max\beta_u$, satisfies $q|\Ord_t(n)|\le1/8$ for all $0\le t\le R$.
\end{corollary}

\begin{proof}
Let $x:=q\gamma2^{w(n)}$. Since $B$ is odd, $B\mid x$ would force $B\mid q\gamma$, which is impossible as
$0<|q\gamma|<B$. By Lemma~\ref{lem:cancel}, $\dist{2^tx/B}\le q|\Ord_t(n)|\le1/8$ for all $t\le R$, contradicting
Lemma~\ref{lem:doubling}.
\end{proof}

It remains to find such an $n$ for suitable $K$. The same $n$ must work at all $R+1$ levels at once. We sample $n$ from
one set $\cS$, independent of $t$, and use Markov's inequality and a union bound over $t$.

\section{The sieve}\label{sec:sieve}

\subsection{Set-up}
For $0\le t\le R$, $u\in\cU$ and $k\ge1$ write
\[
  L_{t,u,k}(n):=m_u(n_t)+k=\frac{P_tn+(P_t-1)\rho^*+\rho_{u,k}}{q_u}.
\]
For $n\equiv n_0\pmod W$ this is a positive integer once $n>\max\beta_u$. Writing $n=n_0+Wx$, it is a linear
polynomial in $x$ with slope $P_tW/q_u\in\ZZ$, which is a unit modulo every prime $p\nmid W$. Let
\[
  \cF:=\{L_{t,u,k}:\ 0\le t\le R,\ u\in\cU,\ K<k\le J,\ (u,k)\ne(0,K+\sigma)\},
\]
and $\kappa:=\#\cF\le(R+1)sK^2$. Put
\[
  X:=W^{10},\quad X_0:=X/W,\quad Y:=4WX,\quad L_X:=\frac{\log Y}{\log D},
\]
so that $\log Y=1.1\log X+\log4$.
Every $L_{t,u,k}(n)$ with $n\le2X$ and $k\le X$ is at most $P_R(2X+\rho^*)+k\le Y$. Let $\cP$ be the set of primes $p$
with $D<p\le z$ and $p\nmid W$ ($z$ is chosen below). For $p\in\cP$ let $\nu(p)$ be the number of residues of $n$ modulo
$p$ with $p\mid\prod_{L\in\cF}L(n)$, so $\nu(p)\le\kappa$, and extend $\nu$ multiplicatively to squarefree $e$
composed of primes of $\cP$. Let $\varepsilon:=1/100$ and
\[
  \lambda:=\sum_{p\in\cP}\frac{\nu(p)}p,\qquad 2h:=\text{least even integer}\ge e^2\kappa(\log L_X+1)+\log(2/\varepsilon)+1,
\]
\[
  z:=X^{1/(8(2h+1))}/\kappa,\qquad \eta:=\frac{\log X}{\log z},\qquad V:=\prod_{p\in\cP}\Bigl(1-\frac{\nu(p)}p\Bigr),
\]
\[
  \cS:=\{n\in(X,2X]:\ n\equiv n_0\ (W),\ p\nmid L(n)\ \text{for all }p\in\cP,\ L\in\cF\}.
\]
We assume
\begin{gather}
  D\ge4\kappa^2,\qquad\kappa\ge100,\qquad\log D\ge76,\tag{C2}\label{eq:C2}\\
  \log X\ge8\cdot10^5(2h+1)\log\kappa,\qquad \log z\ge100,\tag{C3}\label{eq:C3}\\
  \log W\ge\kappa(\log L_X+1)+10.\tag{C4}\label{eq:C4}
\end{gather}
By \eqref{eq:C3}, $\eta=8(2h+1)/(1-8(2h+1)\log\kappa/\log X)\le8.0001(2h+1)$. By the explicit Mertens bounds of
\cite[Thm.~5]{RS62}, $\lambda\le\kappa\sum_{D<p\le z}1/p\le\kappa(\log(\log z/\log D)+1)\le\kappa(\log L_X+1)$. Since every
$p\in\cP$ exceeds $D\ge4\kappa^2$, we have $\nu(p)/p\le1/2$. Using $\log(1-x)\ge-x-x^2$ for $0\le x\le1/2$,
\begin{equation}\label{eq:Vlower}
  V'\ge e^{-\lambda'-\kappa^2/D}\ge\tfrac12e^{-\lambda'}
\end{equation}
for every $\cP'\subseteq\cP$, with $V'$ and $\lambda'$ defined like $V$ and $\lambda$ over $\cP'$.

\subsection{Brun's pure sieve}
The following is Brun's pure sieve \cite[Ch.~2]{HR74} in the form we need, with explicit constants.

\begin{lemma}\label{lem:S}
Assume \eqref{eq:C2}. Let $d\ge1$ be coprime to $W$, let $\cA$ be the set of $n\in(X,2X]$ in one residue class modulo
$Wd$ that is contained in $n_0+W\ZZ$, and let $\cP'\subseteq\cP$ consist of primes not dividing $d$. With
$V':=\prod_{p\in\cP'}(1-\nu(p)/p)$,
\[
  \Bigl|\#\{n\in\cA:\ p\nmid\textstyle\prod_{L\in\cF}L(n)\ \forall p\in\cP'\}-\dfrac{X_0V'}{d}\Bigr|
  \le\varepsilon\,\dfrac{X_0V'}{d}+2X^{1/8}.
\]
\end{lemma}

\begin{proof}
For $n\in\cA$ let $N(n)$ be the number of $p\in\cP'$ dividing $\prod_LL(n)$. For every integer $N\ge0$,
\[
  \sum_{j\le2h-1}(-1)^j\binom Nj\le[N=0]\le\sum_{j\le2h}(-1)^j\binom Nj .
\]
Moreover $\sum_{n\in\cA}\binom{N(n)}j=\sum_{e}\#\{n\in\cA:\ e\mid\prod_LL(n)\}$, the sum over squarefree $e$ composed of
$j$ primes of $\cP'$. Since $\gcd(e,Wd)=1$, the condition $e\mid\prod_LL(n)$ selects $\nu(e)$ classes modulo $Wde$ by
the Chinese remainder theorem. Each class has $X/(Wde)+\theta$ elements in $(X,2X]$, with $|\theta|\le1$. Hence the
count is $(X_0/d)\Sigma_m+\vartheta\sum_{\omega(e)\le m}\nu(e)$ with $|\vartheta|\le1$, $m\in\{2h-1,2h\}$, and
$\Sigma_m:=\sum_{\omega(e)\le m}\mu(e)\nu(e)/e$.

Put $x_p:=\nu(p)/p\in[0,\frac12]$ and $\lambda':=\sum_{\cP'}x_p\le\lambda$. Then $\Sigma_m=\sum_{j\le
m}(-1)^je_j(x)$, where $e_j$ is the $j$-th elementary symmetric function. The same Bonferroni inequalities, applied to
independent events of probabilities $x_p$, give
\[
  |\Sigma_m-V'|\le e_{m+1}(x)\le\frac{\lambda'^{m+1}}{(m+1)!}\le\Bigl(\frac{e\lambda'}{m+1}\Bigr)^{m+1}\le
  e^{-(m+1)}\le\frac\varepsilon2e^{-\lambda'}\le\varepsilon V'.
\]
Here we used $m+1\ge2h\ge e^2\lambda$, $m+1\ge\lambda+\log(2/\varepsilon)$ and \eqref{eq:Vlower}. Finally
$\sum_{\omega(e)\le2h}\nu(e)\le\sum_{j\le2h}(\kappa z)^j\le2(\kappa z)^{2h}=2X^{2h/(8(2h+1))}<2X^{1/8}$.
\end{proof}

With $d=1$ and $\cP'=\cP$: $|\cS|\ge(1-\varepsilon)X_0V-2X^{1/8}>0$ by \eqref{eq:C4} and \eqref{eq:Vlower}.

\subsection{\texorpdfstring{Means of $2^{\omega}$}{Means of 2 to the power omega}}
For $u\in\cU$, $0\le t\le R$ and $k>K$, let $\omega_W(L_{t,u,k})$ be the number of primes $p\mid W$ that divide
$L_{t,u,k}(n)$. This number does not depend on $n\equiv n_0\pmod W$. For $p\nmid q_u$, divisibility by $p$ depends on
$n$ modulo $p$, and $p\mid W$. For $p\mid q_u$ it depends on $P_tn+c$ modulo $pq_u$, and $pq_u\mid q_u\rad(q_u)\mid W$.
The second case is the reason for the factor $\rad(q_u)$ in $W_0$.

\begin{lemma}\label{lem:M}
Assume \eqref{eq:C2}--\eqref{eq:C4}. Expectations are over $n$ uniform in $\cS$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
  \item For $L=L_{t,u,k}\in\cF$: $\E f(L(n))\le c_1\eta\,2^{\omega(k-K)}$ with $c_1:=1.13$.
  \item For $u\in\cU$, $0\le t\le R$ and $J<k\le X$: $\E f(L_{t,u,k}(n))\le c_2L_X\,2^{\omega_W(L_{t,u,k})}$ with
    $c_2:=1.03$.
\end{enumerate}
\end{lemma}

\begin{proof}
First we bound the remainders. By \eqref{eq:C4}, \eqref{eq:Vlower} and $\lambda\le\kappa(\log L_X+1)$,
\begin{equation}\label{eq:rem}
  2X^{1/8}\sqrt Y=4X^{0.675}\le10^{-3}X_0V,
\end{equation}
since $X_0V\ge\frac12X^{0.9}e^{-\lambda}$ and $X^{0.225}=W^{2.25}\ge8000e^{\lambda}$.

(i) Let $n\in\cS$. The primes $p\le D$ dividing $L(n)$ are those of $k-K$, with the same exponents, by (E1) at $n_t$.
No prime of $W_0$ divides $L(n)$, by Lemma~\ref{lem:crt}(2) at $n_t$, and no $p_i$ does, by
Lemma~\ref{lem:shift}(b); both apply because $k\le J\le k_1$. No prime of $\cP$ divides $L(n)$, since $n\in\cS$.
Hence $L(n)=\delta\,m''$, where $\delta$ is the $D$-smooth part of $k-K$, $m''$ is $z$-rough and coprime to $W$, and
$f(L(n))=2^{\omega(k-K)}f(m'')$. Since $m''\le Y$, $f(m'')\le\tau(m'')\le2\#\{d\mid m'':\ d\le\sqrt Y\}$, and every such
$d$ is $z$-rough and coprime to $W$. For such $d$, $\{n\equiv n_0\ (W):\ d\mid L(n)\}$ is one class modulo $Wd$ (the
slope is a unit modulo $d$, also for non-squarefree $d$), and no prime of $\cP$ divides $d$. Lemma~\ref{lem:S} and
\eqref{eq:rem} give
\[
  \sum_{n\in\cS}f(m'')\le2(1+\varepsilon)X_0V\,\Pi_1+2\cdot10^{-3}X_0V,
\]
where
\[
  \Pi_1:=\sum_{\substack{d\le\sqrt Y\\ z\text{-rough}}}\frac1d\le\prod_{z<p\le\sqrt Y}\Bigl(1-\frac1p\Bigr)^{-1},
\]
and $|\cS|\ge(1-\varepsilon-10^{-3})X_0V$. By the explicit Mertens product bounds of \cite[Thm.~7]{RS62} (the
lower bound there needs $x\ge285$, and $\sqrt Y,D\ge285$),
\begin{align*}
  2\Pi_1&\le\frac{\log Y}{\log z}\cdot\frac{1+1/(2\log^2z)}{1-1/(2\log^2\sqrt Y)}\\
  &=\Bigl(1.1+\frac{\log4}{\log X}\Bigr)\eta\cdot\frac{1+1/(2\log^2z)}{1-1/(2\log^2\sqrt Y)}\le1.1001\,\eta .
\end{align*}
Since $\eta\ge1$, $\E f(m'')\le(1.01\cdot1.1001+0.002)\eta/0.989<1.126\,\eta\le c_1\eta$.

(ii) Write $L(n)=\delta_W(n)\,m''$, where $\delta_W(n)$ collects the prime powers of primes dividing $W$. Then
$f(L(n))=2^{\omega_W(L)}f(m'')$, and $m''$ is coprime to $W$, hence $D$-rough (as $A=D!\mid W$). Every divisor
$d\le\sqrt Y$ of $m''$ is coprime to $W$, and $d\mid m''$ if and only if $d\mid L(n)$. For such $d$ the set
$\{n\equiv n_0\ (W):\ d\mid L(n)\}$ is one class modulo $Wd$. To apply Lemma~\ref{lem:S} we drop from the sieve the
primes of $\cP$ dividing $d$, which can only increase the count. So
\[
  \#\{n\in\cS:\ d\mid L(n)\}\le\frac{(1+\varepsilon)X_0V}{d}\prod_{p\mid d,\ p\in\cP}\Bigl(1-\frac{\nu(p)}p\Bigr)^{-1}
  +2X^{1/8}.
\]
Summing over $D$-rough $d\le\sqrt Y$ and using $(1-\nu(p)/p)^{-1}\le(1-\kappa/p)^{-1}$, the $d$-sum is at most
\begin{align*}
  \Pi_2&:=\prod_{D<p\le\sqrt Y}\Bigl(1+\frac{(1-\kappa/p)^{-1}}{p-1}\Bigr)
  \le\prod_{D<p\le\sqrt Y}\Bigl(1-\frac1p\Bigr)^{-1}\Bigl(1+\frac{2\kappa}{p^2}\Bigr)\\
  &\le e^{2\kappa/D}\prod_{D<p\le\sqrt Y}\Bigl(1-\frac1p\Bigr)^{-1},
\end{align*}
because $(1-\kappa/p)^{-1}\le1+2\kappa/p$ for $p\ge2\kappa$, and
$(1-1/p)^{-1}(1+2\kappa/p^2)=1+1/(p-1)+2\kappa/(p(p-1))$. Here $e^{2\kappa/D}\le e^{1/(2\kappa)}\le1.0051$ by
\eqref{eq:C2}. As in (i),
$2\Pi_2\le1.0051\cdot L_X\cdot(1+1/(2\cdot76^2))(1+10^{-6})\le1.0053\,L_X$. With $L_X\ge1$,
$\E f(m'')\le(1.01\cdot1.0053+0.002)L_X/0.989<1.029\,L_X\le c_2L_X$.
\end{proof}

\begin{remark}
In (ii) the hypothesis $q_u\rad(q_u)\mid W$ is needed for $\omega_W$ to be constant on the class. In a toy example with
$q=11$ and only $11\parallel W$, $\omega_W$ took two values on all six forms tested (\texttt{anc/ref\_a}). On toy
instances the sifted means satisfy $\E2^{\omega(m'')}/\eta\le1.007$, and the unsifted means $\le0.65\,L_X$
(\texttt{anc/ref\_a/toy\_sieve\_means.py}).
\end{remark}

\section{Tails, the budget, and the proof of the criterion}\label{sec:budget}

Set $k_1:=4(s+K+R)$. We split $\Ord_t$ into the ranges $(K,J]$ (sifted), $(J,k_1]$ (middle), $(k_1,X]$ (far) and
$(X,\infty)$ (huge). For the far range we assume
\begin{equation}\label{eq:F1}
  k\,(2k)^{(K+1+s)/\log D}\le b^{k/2}\qquad\text{for all }k\ge k_1.\tag{C5}
\end{equation}

\begin{lemma}\label{lem:tails}
Assume \eqref{eq:C1}--\eqref{eq:F1}. For every $0\le t\le R$, $\E|\Ord_t(n)|\le C_\Theta(E_{\rm sift}+E_{\rm mid}+
E_{\rm far}+E_{\rm huge})$, where
\begin{align*}
  E_{\rm sift}&:=c_1\eta\,s\,b^{-K}\frac{b}{(b-1)^2}, &
  E_{\rm mid}&:=c_2L_X\,s\,b^{-K}\,\frac{(K^2+1)b^{1-K^2}}{(b-1)^2},\\
  E_{\rm far}&:=c_2L_X\,s\,2^{R+s}\,\frac{b^{-k_1/2}}{1-b^{-1/2}}, &
  E_{\rm huge}&:=8s\sqrt W\,b^{-X/4}.
\end{align*}
\end{lemma}

\begin{proof}
By \ref{H1} and Tonelli, $\E|\Ord_t|\le C_\Theta\sum_{u}\sum_{k>K}b^{-k}\E f(L_{t,u,k}(n))$.

\emph{Sifted.} By Lemma~\ref{lem:M}(i), and since $2^{\omega(j)}\le j$, the contribution is at most
\[
  c_1\eta s\sum_{k=K+1}^{J}2^{\omega(k-K)}b^{-k}\le c_1\eta sb^{-K}\sum_{j\ge1}jb^{-j}.
\]

\emph{Middle.} For $J<k\le k_1$ the primes $p\le D$ dividing $L(n)$ are those of $k-K$ (E1), and no prime of $W_0$ or
$p_i$ divides $L(n)$ (Lemmas~\ref{lem:crt}(2) and~\ref{lem:shift}(b)). So $2^{\omega_W(L)}=2^{\omega(k-K)}\le k-K$, and
Lemma~\ref{lem:M}(ii) gives at most $c_2L_Xsb^{-K}\sum_{j>K^2}jb^{-j}$. Then use $\sum_{j\ge N}jx^j\le Nx^N/(1-x)^2$.

\emph{Far.} For $k_1<k\le X$, by (E1), Lemma~\ref{lem:crt}(3) and the fact that at most $R$ of the $p_i$ divide
$L(n)$,
\[
  \omega_W(L)\le\omega(k-K)+\frac{(K+1)\log k}{\log D}+s\Bigl(1+\frac{\log2k}{\log D}\Bigr)+R.
\]
With $2^{\omega(k-K)}\le k$ and $2^x\le e^x$, and then \eqref{eq:F1}, this gives
\[
  2^{\omega_W(L)}\le2^{R+s}k(2k)^{(K+1+s)/\log D}\le2^{R+s}b^{k/2}.
\] Then Lemma~\ref{lem:M}(ii) and $\sum_{k>k_1}b^{-k/2}\le b^{-k_1/2}/(1-b^{-1/2})$
give the bound.

\emph{Huge.} For $k>X$, $L(n)\le P_R(2X+\rho^*)+k\le4Wk$ and $f(L)\le\tau(L)\le2\sqrt L$, so the contribution is at
most $s\sum_{k>X}4\sqrt{Wk}\,b^{-k}\le8s\sqrt W\,b^{-X/4}$. For the last step use $\sqrt k\le3^{k/2}\le b^{k/2}$,
so that $\sum_{k>X}\sqrt k\,b^{-k}\le b^{-X/2}/(1-3^{-1/2})<2.4\,b^{-X/2}\le2b^{-X/4}$, as $b^{X/4}\ge3^{1/4}>1.2$.
\end{proof}

\begin{lemma}\label{lem:large}
Fix $b\ge3$ odd, $q$, $C_\Theta$, $r$, $\sigma$, $\gamma$, and constants $L,c_L$ as in Lemma~\ref{lem:shift}(c).
For all sufficiently large $K\equiv0\pmod8$, the parameters above satisfy $K+\sigma\le J$, $\sigma\le D/2$, $r<D$,
$B>q|\gamma|$, $\log H_1\ge\log c_L$, \eqref{eq:C1}--\eqref{eq:F1}, and
\begin{equation}\label{eq:budget}
  8q(R+1)\,C_\Theta\,(E_{\rm sift}+E_{\rm mid}+E_{\rm far}+E_{\rm huge})<1.
\end{equation}
\end{lemma}

\begin{proof}
All implied constants below depend only on the fixed data. We have $\log s=\frac K4\log8$, $R=O(K)$, $k_1\le5s$,
$\log\Gamma=2\log K+O(1)$, and so $\log D=\frac K4\log\Gamma+O(K)=\frac K2\log K+O(K)$ and $\log\kappa=O(K)$. The first four conditions are clear,
and $\log H_1\ge\log A\ge\frac12D\log D\to\infty$.

\eqref{eq:C1}: $s^3\le D$, so $\log N_0\le3D\log D$, $\log Z\le12D\log D$ and $\log\log Z=O(K\log K)$, while $s$ grows
exponentially. The second condition holds because $\log D\sim\frac K2\log K$ and $\log s^3=O(K)$.

Sizes: $\log H_1=\log A+\log W_0\le D\log D+2s\log(3Z)\le30sD\log D$, so by Lemma~\ref{lem:shift}(c)
\begin{gather*}
  \tfrac12D\log D\le\log W\le(L+2)^R\cdot30sD\log D,\\
  \log L_X\le\log\frac{12\log W}{\log D}\le R\log(L+2)+\log(360sD)=O(K\log K).
\end{gather*}

\eqref{eq:C2}: $\log(4\kappa^2)=O(K)$. \eqref{eq:C3}: $2h+1\le e^2\kappa(\log L_X+1)+10=e^{O(K)}$, while
$\log X\ge5D\log D=e^{(1/2+o(1))K\log K}$, and $\log z=\log X/(8(2h+1))-\log\kappa$. \eqref{eq:C4}: the right side is $e^{O(K)}$ and the left side is at least
$\frac12D\log D$.

\eqref{eq:F1}: $K+1\le s$ and $\frac12\log b\ge\frac12\log3>0.549$. Every $k\ge k_1$ satisfies $k\ge4s\ge8$. It
suffices that $\log k\le0.27k$, which holds for all $k\ge8$ (at $k=8$, $\log8<2.08<2.16$, and $0.27k-\log k$ increases
for $k\ge4$), and $(2s/\log D)\log2k\le0.275k$, that is $k/\log2k\ge7.28\,s/\log D$. The function $k/\log2k$ is
increasing for $k\ge2$, and at $k=4s\le k_1$ the inequality follows from $\log D\ge1.82\log8s$. This holds for large
$K$, since $\log D\sim\frac K2\log K$ and $\log8s=O(K)$.

\eqref{eq:budget}: by $\eta\le8.0001(2h+1)\le61\kappa(\log L_X+1)$, $\kappa\le(R+1)sK^2$ and $b/(b-1)^2\le3/4$,
\begin{align*}
  8q(R+1)C_\Theta E_{\rm sift}&\le414\,qC_\Theta(R+1)^2K^2(\log L_X+1)\,s^2b^{-K}\\
  &=O\bigl(K^5\log K\bigr)\Bigl(\frac{\sqrt8}b\Bigr)^K\to0,
\end{align*}
because $s^2=8^{K/2}$ and $b\ge3>\sqrt8$. Next, $\log(8q(R+1)C_\Theta E_{\rm mid})\le\log L_X+O(K)-(K^2-1)\log
b\to-\infty$, since $L_X=e^{O(K\log K)}$. Also $\log(8q(R+1)C_\Theta E_{\rm far})\le O(K\log K)+(R+s)\log
2-2(s+K+R)\log b\to-\infty$, since $s$ grows exponentially. Finally $E_{\rm huge}$ is negligible because $X=W^{10}$.
So each of the four terms is below $1/4$ for large $K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
Suppose $\sum\Theta(n)b^{-n}=\alpha/q$. Choose $K$ as in Lemma~\ref{lem:large}, and build $\cU$, $a$, $\tau_u$, the
$p_i$, $n_0$ and $\cS$ in the order $K\to(s,J,\Gamma,B,R)\to k_1\to D\to(A,N_0,a,\tau_u,W_0)\to(p_i,n_0,W)\to X\to
(h,z,\cP,\cS)$. Each step uses only earlier data. By Lemma~\ref{lem:S}, $\cS\ne\emptyset$. For each $t$, Markov's
inequality and Lemma~\ref{lem:tails} give
\begin{align*}
  \frac{\#\{n\in\cS:\ q|\Ord_t(n)|>1/8\}}{|\cS|}&\le8q\,\E|\Ord_t|\\
  &\le8qC_\Theta(E_{\rm sift}+E_{\rm mid}+E_{\rm far}+E_{\rm huge}).
\end{align*}
Summing over the $R+1$ levels and using \eqref{eq:budget}, some $n\in\cS$ has $q|\Ord_t(n)|\le1/8$ for all $0\le
t\le R$. Such an $n$ satisfies $n\equiv n_0\pmod W$ and $n>X>\max\beta_u$. This contradicts
Corollary~\ref{cor:goal}.
\end{proof}

\section{Explicit values, controls, and remarks}\label{sec:controls}

\subsection{\texorpdfstring{How large must $K$ be?}{How large must K be?}}
Table~\ref{tab:K0} lists the least $K=K_0\equiv0\pmod8$ that is admissible for $\Theta=f$, that is, for the
irrationality of $S(b)$ with denominator $q$. It was computed by \texttt{anc/ref\_budget/table\_k0.py}, which calls the
routine of \texttt{anc/ref\_budget/ref\_budget.py}, written independently from the text of
Sections~\ref{sec:crt}--\ref{sec:budget}. It uses Arb ball arithmetic and checks the side conditions of
Lemma~\ref{lem:large}, \eqref{eq:C1}--\eqref{eq:F1} and \eqref{eq:budget} literally, with $c_1=1.13$, $c_2=1.03$, the
exact $\eta$ of Section~\ref{sec:sieve}, $\sigma=1$, $R=\lceil(K+1)\log_2b\rceil$, $k_1=4(s+K+R)$, $\Gamma=10(J+1)$,
and growth factor $L+2=7.5$ in Lemma~\ref{lem:shift}(c) (Heath-Brown's $L=5.5$). Requirements that need a quantity
to be large are checked against lower bounds, and the budget terms against upper bounds. \eqref{eq:F1} is checked on
the whole range $k\ge k_1$, through the monotonicity used in the proof of Lemma~\ref{lem:large}. In every cell
$K_0-8$ fails, either at the sifted term or, for the entries $32$, at the condition $\log D\ge76$ of \eqref{eq:C2}.
With growth factor $7$ (Xylouris's $L=5$) only the entry $4792$ changes, to $4784$. At $b=3$ the sifted term at $K_0$
is $0.12$, $0.09$ and $0.20$ decades below its bound for the three values of $q$, and the other terms have margins of
thousands of decades. The script \texttt{anc/b3/budget\_b3.py}, written separately, uses growth factor $7$ by
default, and so do its stored runs at $b=3$: they give $760$, $976$, $4784$ with $\Gamma=10(J+1)$, matching the
growth-factor-$7$ values above, and $760$, $976$, $4792$ with $\Gamma=2000(J+1)$. Its stored runs at $b=5$ give the
row $b=5$. Called with $\Gamma=10(J+1)$ and growth factor $7.5$, its function \texttt{K0} reproduces every row of
Table~\ref{tab:K0}, including $b=7,9,15$ (\texttt{anc/paper\_ref2/b3\_crosscheck\_out.json}). All values assume $\log c_L\le\log H_1$. In every cell $\log H_1>10^{42}$,
and at $b=3$ even $\log H_1>10^{1461}$. For a linear combination, $q$ is replaced by $qC_\Theta$ and $\sigma$ may be
up to $2r$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
 & $q=10$ & $q=10^6$ & $q=10^{100}$\\
\midrule
$b=3$ & $760$ & $976$ & $4792$\\
$b=5$ & $56$ & $80$ & $480$\\
$b=7$ & $32$ & $48$ & $296$\\
$b=9$ & $32$ & $40$ & $232$\\
$b=15$ & $32$ & $32$ & $160$\\
\bottomrule
\end{tabular}
\medskip
\caption{The least admissible $K_0\equiv0\pmod8$ for $\Theta=f$ with the octagon array, $\Gamma=10(J+1)$ and
growth factor $7.5$ (\texttt{anc/ref\_budget/table\_k0\_out.json}).}\label{tab:K0}
\end{table}

With the earlier array of Remark~\ref{rem:dodecagon} the condition \eqref{eq:budget} fails at $b=3$ for every $K$. Indeed
$\eta\ge8(2h+1)\ge8e^2\kappa$ and $\kappa=(R+1)(sK^2-1)$, so with $s=12^{K/4}$
\[
  8q(R+1)E_{\rm sift}\ge400\,q(R+1)^2(K^2-1)\Bigl(\frac{12}9\Bigr)^{K/2}>1 .
\]
Numerically the sifted term exceeds its bound by $12.8$, $95.5$ and $775$ decades at $K=20$, $1200$ and $12000$
(\texttt{anc/b3/budget\_b3.py}, \texttt{anc/ref\_budget/}).

\subsection{Controls}
Each of the following series is rational, or each relation is true, so any correct proof must fail on it. We name the
step at which ours fails. The demonstrations are exact and are in \texttt{anc/}.

\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item \emph{$\Theta\equiv1$, value $1/(b-1)$.} \ref{H1} holds; \ref{H2} and \ref{H3} fail, since
    $\Theta(Qm)=\Theta(m)$. Cancellation works trivially and the budget passes, even at $b=3$, since
    $\E|\Ord_t|\le sb^{-K}/(b-1)$. The proof fails at the doubling step: the slot coefficient is $1$ at every level, so
    $y_{t+1}=y_t$. For $B=5^5$ and $q=7$ the
    distance is $7/3125$ at all $13$ levels.
  \item \emph{$\Theta(m)=m$, i.e.\ $\sum\varphi(n)/(b^n-1)=b/(b-1)^2$.} Fails at the cancellation step: the arguments
    on a fibre share the numerator $n+\rho$ but have unequal values $(n+\rho)/q_u$. On toy instances every fibre sum is
    nonzero.
  \item \emph{$b=2^j$.} The doubling lemma fails: $y_0=0$ is possible, since $b^{K+\sigma}\mid q2^w$ for large $w$.
    For $b=4$, $K=8$, $\sigma=1$, $q=7$, $\gamma=1$ and $w=19$ we have $B=4^9\mid7\cdot2^{19}$, and all $R+1=19$
    distances are $0$ (\texttt{anc/b3/controls\_b3.py}). The budget is no obstacle here; see~(h).
  \item \emph{Periodic coefficients, $\Theta(m)=c(m\bmod P)$ with $P\mid A$.} The value is rational. Fibre cancellation
    holds, since $m_u+k\equiv k-K\pmod A$, the retained signed sum is exactly $0$, and the budget passes. The proof
    fails at the prime shift: $P_t\equiv1\pmod A$, so $\Theta(m^*(n_t))=\Theta(m^*(n))$ does not double; \ref{H2}
    fails. With $P\nmid A$ the cancellation step already fails. A toy instance with the octagon array for $K=8$
    ($64$ tails), $P=12$, $A=\operatorname{lcm}(1,\dots,4096)$ and $t=0,\dots,3$ confirms all of this: every fibre sum
    vanishes for $k\le8$, the whole signed sum over $k\le200$ vanishes, $m^*(n_t)=P_tm^*(n)$, and the slot value is
    $-1$ at every level (\texttt{anc/b3/controls\_b3.py}).
  \item \emph{The relation $\sum_{j\ge1}\lambda(j)2^{\omega(j)}S(b^j)=1/b$.} Here $c_j=\lambda(j)2^{\omega(j)}$ is the
    Dirichlet inverse of $f$, and the coefficient is $\Theta(n)=[n=1]$. Here $r=\infty$, and \ref{H3} fails: no
    $t>1$ is free of all primes, and $\Theta(t)=0\ne f(t)$ for $t>1$. In the proof the slot value would be
    $\Theta(m^*)=0$, so $y_0=0$ and the doubling step gives nothing. Truncated at any finite $r$, the coefficient is nonzero at $t$ free of primes $\le r$ (e.g.\ $8$ at $t=1001$), and the
    truncated sum is irrational by Theorem~\ref{thm:main}.
  \item \emph{The identity $S(b)+S(-b)=4\sum_{a\ge1}(-1)^{a-1}S(b^{2^a})$.} Both sides have coefficient $2f(n)$ at even
    $n$ and $0$ at odd $n$, because $\sum_{a=1}^{v}(-1)^{a-1}f(2^{v-a})=1$ for $v\ge1$. This is a true relation inside
    the family of Theorem~\ref{thm:main}, with infinitely many terms. Its coefficient vanishes identically, so there is no
    slot; the finite support used in the proof of Lemma~\ref{lem:slot} is exactly what fails. Truncated at $2^a\le r$, the least $\sigma$
    with $G(\sigma)\ne0$ is the least power of $2$ exceeding $r$. For $r$ a power of $2$ this is $2r$; examples
    attaining $2r$ for every $r$ are given in Lemma~\ref{lem:slot}. For $r=2$ the slot is $\sigma=4$. A toy instance with $D=7$,
    $A=7!$ and shift primes of $22$, $44$ and $88$ digits confirms $G(m^*(n_t))=-4\cdot2^{w+t}$ at $t=0,\dots,3$,
    while the slots $\sigma=1,2$ give $0$ (\texttt{anc/wc/slot\_toy.py}).
  \item \emph{The valuation condition $\sigma\le D/2$.} With $A=3!$ and $\sigma=4$, the congruence $m^*\equiv4\pmod A$
    does not fix the $2$-part of $m^*$, and $G(m^*)=0$ in $153$ of $300$ random cases (\texttt{anc/wc/neg\_E1.py}).
  \item \emph{$b=2$ and $b=4$.} For $b=4$ the budget passes, since $s^2b^{-K}=2^{-K/2}$: the sifted term is
    $13.7$, $101$ and $280$ decades below its bound at $K=200$, $800$, $2000$. The proof fails at the doubling step,
    as in (c). For $b=2$ it fails at both steps: $B=2^{K+\sigma}$ is even, and $s^2b^{-K}=2^{K/2}$, so the estimate
    displayed after Table~\ref{tab:K0}, with $(12/9)^{K/2}$ and $b/(b-1)^2=3/4$ replaced by $2^{K/2}$ and $2$, shows that
    \eqref{eq:budget} fails for every $K$ (numerically by $46$ decades at $K=200$ and $2434$ at $K=16000$;
    \texttt{anc/b3/controls\_b3.py}, \texttt{anc/ref\_budget/}). Likewise $b=3$ with the earlier array fails at the
    budget, as shown after Table~\ref{tab:K0}.
\end{enumerate}

Two further negative tests. If the shift primes are taken $\equiv1$ only modulo $A\prod_uq_u$, dropping the square
part of $W_0$, the balance of Lemma~\ref{lem:crt}(1) fails at level~$1$ in every sample. And forcing
$n\equiv-\rho^*\pmod{p_1}$ gives slot increments $0,0,1,2$ instead of $0,1,2,3$ (\texttt{anc/toy\_shift\_check.py},
\texttt{anc/reproof\_ds/shift\_reproof.py}).

\subsection{Remarks}

\begin{remark}[the cost of an array]\label{rem:arrays}
The threshold $b>\sqrt8$ comes from the product of two factors: $\sum_u|\varepsilon_u|=s$, which multiplies every tail
in the bound for $\E|\Ord_t|$, and the sieve dimension $\kappa=s\,K^{O(1)}$, which enters the mean of $2^\omega$ over
the sifted set. So an array costs $s^2$ in the budget. The parameter $M=s^2$ enters only \eqref{eq:C1} and the size of
$N_0$, not the budget. Any array with properties (a)--(c) of Lemma~\ref{lem:array}, with $\log\max u=O(K\log K)$ and
$s\le\rho^K$ where $\rho^2<b$, gives the result at $b$ by the same proof. The earlier array has $\rho=12^{1/4}$, the
octagon array $\rho=8^{1/4}$. A signed block with $m$ zero slopes has at least $2m$ points. Indeed, for each zero
slope $k$ the largest and the smallest value of $kU-V$ on the block are each attained at least twice, so the convex
hull has two edges in each of the $m$ directions. The octagon blocks attain this bound for $m=4$. For four consecutive
slopes an integer programme over a bounded box finds no block with fewer than $12$ points [Numerical;
\texttt{anc/b3/ghost\_ilp.py}]. We know no exponential lower bound for $s$. Blocks with fewer points per slope and
small chord slopes would lower $K_0$ substantially.
\end{remark}

\begin{remark}[other coefficients]
For $\sum g^{\omega(n)}b^{-n}$ with an integer $g\ge3$ the multiplier identity \ref{H2} holds with $2$ replaced by
$g$, and the doubling lemma by a $g$-fold analogue. But the sifted mean of $g^{\omega}$ is of order $\eta^{g-1}$. So
the analogous budget needs roughly $b>8^{g/4}$. We have not written this out.
\end{remark}

\begin{remark}[what the earlier preprints give]
The preprint \cite{tw26b} proves that $1,S_1(b),S_2(b),\dots$ are linearly independent for every $b\ge2$, where
$S_j(b)$ is the sum of $1/(b^m-1)$ over squarefree $m$ with exactly $j$ prime factors. Equivalently,
$\sum_nP(\omega(n))b^{-n}\notin\QQ$ for nonconstant $P\in\QQ[x]$. Its detection step is a moment test that needs a
coefficient growing polynomially in $\omega$. It does not apply to $2^{\omega}$, whose relevant ``slope'' lives modulo
$b^{K+1}$, and that is why the doubling lemma is used here. The earlier preprint \cite{tw26a} treats sums over primes.
We use from these papers the balancing construction, which we reprove, and the product structure of the array. The
octagon blocks are new.
\end{remark}

\section{Ancillary files}\label{sec:anc}

The directory \texttt{anc/} contains Python scripts and their JSON outputs. They use exact integer and rational
arithmetic (Python integers, \texttt{fractions}, python-flint, sympy), or Arb balls for the budget, and no
multiprocessing. Run each script from its own directory. The scripts were written against internal drafts of
this proof, and their comments use their numbering. Lemma~O there is Lemma~\ref{lem:array} here (with
Lemma~\ref{lem:blocks}), and PILOT\_B3 is the internal report on it. In \texttt{b3/} and \texttt{ref\_budget/},
``Lemma~3.1'' of the paper means the earlier array of Remark~\ref{rem:dodecagon}; Sections~\ref{sec:crt}--\ref{sec:budget}
are numbered as here. In the older scripts, Lemma~2 is the array lemma (in \texttt{legacy/}, the earlier array),
Lemma~3$'$ is Lemma~\ref{lem:crt}, (E1)/(E2) are Lemma~\ref{lem:E}, Lemma~S and Lemma~M are Lemmas~\ref{lem:S}
and~\ref{lem:M}, and Lemma~J is Lemma~\ref{lem:slot}.
\begin{itemize}[leftmargin=2em]
  \item \texttt{b3/octagon.py}: the blocks $\cO_c$, $\cOm_c$ for $2\le c\le12$: zero slopes, chord slopes, cone,
    injectivity above slope $8$; $c=10$ is the least good value. \texttt{b3/array\_b3.py}: the octagon array for
    $K=8,16$ ($s=64$, $4096$): (a), (b) with nontrivial fibres, injectivity for $K<k\le60K$, and the exact largest
    chord slope.
  \item \texttt{ref\_o/ref\_o\_check.py}: an independent check of Lemmas~\ref{lem:blocks} and~\ref{lem:array}
    (written from the statements): all $28$ chords of each block for $2\le c\le60$, all $128$ sign patterns, the array
    for $K=8,16,24$ ($s$ up to $262144$) at three values of $\Gamma$, random fibre-constant weights, the least
    $\Gamma$ with all chord slopes below $K+1$, and the collisions at $k=K+1$ for $c=8,9$.
  \item \texttt{paper\_ref2/}: the last referee check of this text. \texttt{b3\_crosscheck.py}: \texttt{K0} of
    \texttt{b3/budget\_b3.py} with $\Gamma=10(J+1)$ and growth factors $7.5$ and $7$, for every row of
    Table~\ref{tab:K0}. \texttt{table\_rerun.py}: the loop of \texttt{ref\_budget/table\_k0.py} run again and
    compared with the stored output. \texttt{octagon\_ref2.py}: an exact check of Lemmas~\ref{lem:blocks} and~\ref{lem:array} and
    Remark~\ref{rem:c}, written from the statements. \texttt{controls\_ref2.py}: controls (c), (d) and (h), written
    independently of \texttt{b3/controls\_b3.py}.
  \item \texttt{ref\_budget/ref\_budget.py}: an independent implementation of the budget of
    Sections~\ref{sec:crt}--\ref{sec:budget} with the array as a parameter: $b=3$ and $b=5$ for both arrays, the
    controls $b=2$ and $\Theta\equiv1$, and the earlier array at $b=3$. \texttt{ref\_budget/table\_k0.py}:
    Table~\ref{tab:K0}.
  \item \texttt{b3/budget\_b3.py}: a second implementation of the budget at $b=3$ (default growth factor $7$ and
    $\Gamma=2000(J+1)$; stored variants with $\Gamma=10(J+1)$, with $J=17K$, and a check of growth factor $7.5$ at
    $K_0$), and the earlier array at $b=3$. \texttt{b3/controls\_b3.py}: controls (c), (d)
    and (h). \texttt{b3/ghost\_ilp.py} and \texttt{b3/ilp\_*.json}: the integer programmes of
    Remark~\ref{rem:arrays} (SciPy/HiGHS; every solution is verified exactly).
  \item \texttt{toy\_shift\_check.py}, \texttt{ref\_b/lemma3\_toy.py}: Lemmas~\ref{lem:crt}, \ref{lem:E} and the shift
    on toy instances, including adversarial $k$ at which every prime of $W_0$ divides $m_u+k$. The toys use small
    arrays with properties (a)--(c), which is all that these lemmas use.
  \item \texttt{doubling\_check.py}, \texttt{reproof\_ds/doubling\_reproof.py}: exhaustive check of
    Lemma~\ref{lem:doubling} and of its sharp $R$.
  \item \texttt{reproof\_ds/shift\_reproof.py}: Lemma~\ref{lem:shift} on a toy instance with fully factored
    arguments, together with negative tests.
  \item \texttt{ref\_a/toy\_sieve\_means.py}: Lemmas~\ref{lem:S} and~\ref{lem:M} on toy progressions (exact counts).
  \item \texttt{mertens\_small.py}: the bound $\sum_{p\le y}1/p<\log\log y+1$ for $3\le y\le400$ (least margin
    $0.26$, at $y=3$).
  \item \texttt{wc/lemmaJ\_check.py}: exact rank for Lemma~\ref{lem:slot} ($2\le r\le18$) and the multiplier identity.
    \texttt{wc/slot\_sharp\_check.py}: the sharpness examples of Lemma~\ref{lem:slot} for $2\le r\le18$.
    \texttt{wc/slot\_toy.py} and \texttt{wc/neg\_E1.py}: controls (f) and (g).
  \item \texttt{indep/indep\_check.py}, \texttt{indep/joint\_check.py}: the slot identity, the multiplier identity,
    formal independence of the families, and the in-family identity of control (f).
  \item \texttt{legacy/}: scripts for the earlier array of Remark~\ref{rem:dodecagon}, kept for reference. They are
    not used by the proof given here. \texttt{lemma2\_check.py} and \texttt{ref\_b/array\_check.py} check that array
    for $K=4,8,12$. \texttt{budget.py}, \texttt{budget\_paper.py} and \texttt{ref\_c/budget\_ref.py} evaluate the
    budget with it at $b\ge5$. \texttt{ref\_a/budget\_recheck.py} checks the constants $c_1,c_2$ over those parameter
    ranges.
\end{itemize}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The
author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

@article{Erd48,
  author  = {Erd{\H o}s, P.},
  title   = {On arithmetical properties of {L}ambert series},
  journal = {J. Indian Math. Soc. (N.S.)},
  volume  = {12},
  year    = {1948},
  pages   = {63--66},
}

@book{EG80,
  author    = {Erd{\H o}s, P. and Graham, R. L.},
  title     = {Old and New Problems and Results in Combinatorial Number Theory},
  series    = {Monographies de L'Enseignement Math\'ematique},
  volume    = {28},
  publisher = {Universit\'e de Gen\`eve},
  address   = {Geneva},
  year      = {1980},
}

@misc{EP257,
  author       = {Bloom, T. F.},
  title        = {Erd{\H o}s {P}roblem \#257},
  howpublished = {\url{https://www.erdosproblems.com/257}},
  note         = {status ``open'' as of December 2026},
}

@article{DT19,
  author  = {Duverney, D. and Tachiya, Y.},
  title   = {Refinement of the {C}howla--{E}rd{\H o}s method and linear independence of certain {L}ambert series},
  journal = {Forum Math.},
  volume  = {31},
  number  = {6},
  year    = {2019},
  pages   = {1557--1566},
  doi     = {10.1515/forum-2018-0299},
}

@misc{Kri26,
  author       = {Krisman, S.},
  title        = {Irrationality and linear independence of {L}ambert series over squarefree exponents at even bases},
  howpublished = {Hexagon preprint 2612.01113v1, \url{https://hexagonmath.org/2612.01113v1}},
  year         = {2026},
}

@misc{Rin26,
  author       = {Ringer, S.},
  title        = {The {E}rd{\H o}s--{B}orwein constant and the digits of {L}ambert series},
  howpublished = {Hexagon preprint 2612.01141v1, \url{https://hexagonmath.org/2612.01141v1}},
  year         = {2026},
  note         = {AI-assisted; with a Lean development that we have not checked},
}

@misc{tw26a,
  author       = {{twinheterodox}},
  title        = {Prime {L}ambert sums at powers of one base},
  howpublished = {Hexagon preprint 2611.01468v1, \url{https://hexagonmath.org/2611.01468v1}},
  year         = {2026},
  note         = {AI-assisted, unrefereed},
}

@misc{tw26b,
  author       = {{twinheterodox}},
  title        = {Lambert sums over products of distinct primes},
  howpublished = {Hexagon preprint 2612.00132v1, \url{https://hexagonmath.org/2612.00132v1}},
  year         = {2026},
  note         = {AI-assisted, unrefereed},
}

@article{RS62,
  author  = {Rosser, J. B. and Schoenfeld, L.},
  title   = {Approximate formulas for some functions of prime numbers},
  journal = {Illinois J. Math.},
  volume  = {6},
  year    = {1962},
  pages   = {64--94},
}

@article{Lin44a,
  author  = {Linnik, U. V.},
  title   = {On the least prime in an arithmetic progression. {I}. {T}he basic theorem},
  journal = {Rec. Math. [Mat. Sbornik] N.S.},
  volume  = {15(57)},
  year    = {1944},
  pages   = {139--178},
}

@article{Lin44b,
  author  = {Linnik, U. V.},
  title   = {On the least prime in an arithmetic progression. {II}. {T}he {D}euring--{H}eilbronn phenomenon},
  journal = {Rec. Math. [Mat. Sbornik] N.S.},
  volume  = {15(57)},
  year    = {1944},
  pages   = {347--368},
}

@article{HB92,
  author  = {Heath-Brown, D. R.},
  title   = {Zero-free regions for {D}irichlet {$L$}-functions, and the least prime in an arithmetic progression},
  journal = {Proc. London Math. Soc. (3)},
  volume  = {64},
  number  = {2},
  year    = {1992},
  pages   = {265--338},
}

@article{Xyl11a,
  author  = {Xylouris, T.},
  title   = {On the least prime in an arithmetic progression and estimates for the zeros of {D}irichlet {$L$}-functions},
  journal = {Acta Arith.},
  volume  = {150},
  number  = {1},
  year    = {2011},
  pages   = {65--91},
}

@phdthesis{Xyl11b,
  author = {Xylouris, T.},
  title  = {{\"U}ber die {N}ullstellen der {D}irichletschen {L}-{F}unktionen und die kleinste {P}rimzahl in einer
            arithmetischen {P}rogression},
  school = {Universit{\"a}t Bonn},
  year   = {2011},
  note   = {Bonner Mathematische Schriften 404},
}

@book{HR74,
  author    = {Halberstam, H. and Richert, H.-E.},
  title     = {Sieve Methods},
  series    = {London Mathematical Society Monographs},
  volume    = {4},
  publisher = {Academic Press},
  address   = {London--New York},
  year      = {1974},
}

\end{document}